\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Weak Hopf algebra structures on Cartan numbers},
            pdfauthor={Tao Zhang},
            pdfkeywords={Cartan numbers; weak Hopf algebras; Frobenius systems}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathcal S}
\newcommand{\Hy}{\mathbb K}
\newcommand{\ii}{\mathbf i}
\newcommand{\jj}{\mathbf j}
\newcommand{\kk}{\mathbf k}
\newcommand{\iu}{\mathrm i}
\newcommand{\id}{\operatorname{id}}

\newcommand{\eps}{\varepsilon}
\newcommand{\IL}{I^{L}}
\newcommand{\IR}{I^{R}}
\newcommand{\ten}{\otimes}
\newcommand{\D}{\Delta}
\title{Weak Hopf algebra structures on Cartan numbers}
\author{Tao Zhang}
\address{School of Mathematics and Statistics (School of Cryptology),
Henan Normal University, Xinxiang 453007, P. R. China}
\date{}
\begin{document}
\begin{abstract}
We investigate weak Hopf algebra structures on Cartan numbers and their
complexification. A change to matrix units verifies the two parameter
families of Tang and Chen on the complex hybrid algebra, and gives explicit
Cartan-coordinate formulas for the coproduct, antipode, counital maps
and integrals. Over $\C$ all such structures are isomorphic; over $\R$
there are exactly two classes, distinguished by their counital algebra
$\R\oplus\R$ or $\C$. Over the dual-number ring, every structure on the
free Cartan algebra of rank four is the scalar extension of its reduction
up to a unique identity-reducing isomorphism. All infinitesimal coordinate
changes are given by inner derivations.
We then prove that a central simple algebra admitting a weak bialgebra
structure must be split, and reconstruct its structure from a normalized
Frobenius system on the target algebra. This gives classification criteria
for matrix algebras of arbitrary size. In particular, the commutative-base
classes on $M_n(\R)$ number $\lfloor n/2\rfloor+1$; for $n\le3$ these
exhaust the structures. We give the complete real and complex classifications
at $n=4$, including infinite families obtained from noncommutative bases.
Finally we show that, unlike the Cartan algebra itself, its tensor square
admits a weak Hopf structure over the dual-number ring that is not
isomorphic to the scalar extension of its reduction.
\end{abstract}
\maketitle

\section{Introduction}
Weak Hopf algebras, introduced by B\"ohm, Nill and Szlach\'anyi
\cite{BNS}, generalize both ordinary Hopf algebras and algebras of
finite groupoids. In their definition the coproduct preserves
multiplication but need not preserve the unit, and the usual counit
and antipode identities are replaced by weaker identities. The
images of the two counital maps are separable subalgebras and play a
substantial role in the theory of integrals and in the study of
extensions of algebras; see \cite{BNS,KN,NV}. In particular, unlike
an ordinary Hopf algebra, a weak Hopf algebra may have a simple
underlying algebra that admits no one-dimensional representation.

The algebra of Cartan numbers was introduced by \"Ozt\"urk \cite{Ozturk}
in connection with rotations about lightlike axes. It is a
four-dimensional real associative algebra with two nilpotent units
and one involutory unit. The hybrid algebra of \"Ozdemir \cite{Ozdemir}
has different defining units but is isomorphic to the same algebra
of real matrices of order two. In \cite{TC}, Tang and Chen gave
explicit weak Hopf structures on the complexified hybrid algebra
and determined their counital subalgebras and spaces of integrals.
This suggests studying their formulas in the Cartan basis. The
isomorphism between the underlying algebras is important: a formal
replacement of the hybrid units by Cartan units does not preserve
their multiplication, and a structure obtained by conjugation or
transport through an isomorphism is not intrinsically a new weak
Hopf algebra.

The standard matrix-unit construction is the weak Hopf algebra
of the pair groupoid; see also \cite[Example~7.1]{Kadison}.
For a finite separable field extension $E/K$, Szlach\'anyi
\cite[Section~3.1]{Szlachanyi} constructs a weak Hopf algebra on
$\operatorname{End}_K(E)$ using the field trace and its separability
element. For $E=\C$, $K=\R$ this gives a nonsplit real weak Hopf
structure on $M_2(\R)$. Both types of representative are therefore
known in the general theory. The issue is to identify the Cartan
coordinate forms and to determine whether these exhaust all
structures on the fixed algebra, including over a nonreduced
coefficient ring.

The first part of the investigation addresses three related problems over fields. First, one must determine whether
the detailed structure formulas in the hybrid construction satisfy
all the weak Hopf identities, rather than merely verifying selected
basis elements. Secondly, one must express the transported maps and
integrals in the natural Cartan coordinates, in which the two
lightlike units both square to zero. Thirdly, the original
construction is over $\C$, whereas Cartan numbers are usually
defined over $\R$. A classification over $\C$ does not by itself
settle the real problem.

We follow the order of investigation in \cite{TC}: the coalgebra
identities, compatibility of the coproduct and counit, antipode,
source and target algebras, and integrals. Instead of repeating long
tensor expansions, we identify a basis of four matrix units
adapted to the coproduct and verify every axiom directly on it.
The two complex parameter families of \cite{TC} are recovered
exactly by choosing the shear parameter to be $\iu$ or $-\iu$.
The Cartan formulas also admit arbitrary shear parameters, including
real ones. Beyond the transported results, the classification
argument shows why no further complex isomorphism classes occur.
Over the real field, conjugation on the four group-like elements
gives the nonsplit class, whose explicit identification with
\cite[Section~3.1]{Szlachanyi} is established in Section~6.
Our classification uses these known representatives and proves
that they exhaust the structures on the fixed real Cartan algebra.
We further ask whether scalar extension to the dual-number ring
permits additional first-order structures. The answer is negative:
lifting the four orthogonal idempotents of the dual convolution
algebra produces a unique lifted group-like matrix-unit basis.
This gives a relative rigidity theorem, without assuming that the
coproduct is cocommutative. The isomorphism inducing the identity
on the real reduction also determines the infinitesimal terms
in arbitrary fixed coordinates.

The preceding questions concern the four-dimensional Cartan
algebra. Its matrix representation raises a further structural
problem: to what extent does the classification depend on the
matrix size, and can an analogous structure exist on a nonsplit
central simple algebra, such as the Hamilton quaternions? The
endomorphism and counital action mechanisms of
Schauenburg \cite{Schauenburg} and Szlach\'anyi \cite{Szlachanyi}
provide a route to this question. Minimal weak Hopf algebras
with noncommutative bases were classified by Nikshych
\cite[Proposition~3.4]{Nikshych}. We use these classical
results as the structural background, rather than regard their
specializations as new constructions. The counital action of a
central simple weak bialgebra is shown to be faithful and
irreducible by comparing its module endomorphisms with the
centre of its target algebra. It follows that the underlying
algebra is split. We then establish a reconstruction and
isomorphism criterion in terms of the normalized Frobenius
system of the target algebra. This yields a uniform
classification of the commutative-base structures in all
matrix sizes, a complete description in size four with
noncommutative bases, and an explanation of why the tensor
product of two Cartan weak Hopf algebras does not exhaust
the structures on their tensor square. The deformation
question also changes at size four: an explicit nontrivial
dual-number lift is detected by the value of the counit at
the identity. The arguments distinguish the known
Frobenius constructions from the classification and rigidity
questions on fixed Cartan matrix algebras.

The organization of this paper is as follows. Section~2 recalls the two
number algebras and the weak Hopf axioms. Section~3 verifies the
hybrid construction and establishes a matrix-unit criterion.
Section~4 constructs the Cartan-coordinate family and computes its
counital maps and separability idempotent. Section~5 determines its
integrals. Section~6 proves the classification over $\C$ and $\R$
and gives the nonsplit real formulas. Section~\ref{sec:dual}
establishes the classification over the dual-number ring and
describes the infinitesimal structure maps.
Section~\ref{sec:higher} studies central simple weak bialgebras,
the reconstruction from Frobenius systems, higher matrix orders
and the first nontrivial dual-number lift on a Cartan tensor
square. The final section discusses further questions.

\section{Preliminaries}
\subsection{Weak Hopf algebras}
All vector spaces and tensor products are over a field $\F$,
which in this paper is either $\R$ or $\C$ unless explicitly
specified otherwise. Section~\ref{sec:dual} treats free modules
over the dual-number ring, with all tensor products and
structure maps taken over the stated commutative coefficient ring. We omit the summation sign in Sweedler
notation $\D(x)=x_{(1)}\ten x_{(2)}$ and put
$\D^2=(\D\ten\id)\D=(\id\ten\D)\D$.

\begin{definition}[\cite{BNS}]
A weak Hopf algebra is a unital associative algebra $H$ with a
coassociative counital coalgebra structure $(\D,\eps)$ and a linear
map $S:H\to H$ satisfying, for all $x,y,z\in H$,
\begin{align}
\D(xy)&=\D(x)\D(y),\label{w1}\\
\eps(xy_{(1)})\eps(y_{(2)}z)
 &=\eps(xyz)=\eps(xy_{(2)})\eps(y_{(1)}z),\label{w2}\\
(\D(1)\ten1)(1\ten\D(1))&=\D^2(1)
 =(1\ten\D(1))(\D(1)\ten1),\label{w3}\\
x_{(1)}S(x_{(2)})&=\eps_t(x),\qquad
S(x_{(1)})x_{(2)}=\eps_s(x),\label{w4}\\
S(x_{(1)})x_{(2)}S(x_{(3)})&=S(x),\label{w5}
\end{align}
where
\begin{equation}\label{st}
\eps_t(x)=\eps(1_{(1)}x)1_{(2)},\qquad
\eps_s(x)=1_{(1)}\eps(x1_{(2)}).
\end{equation}
\end{definition}
Let $H_t=\eps_t(H)$ and $H_s=\eps_s(H)$. A separability element
of an algebra $B$ is a tensor $E\in B\ten B$ such that
\begin{equation}\label{sep}
 (z\ten 1)E=E(1\ten z),\qquad m(E)=1
 \quad(z\in B).
\end{equation}
The counital subalgebras $H_t$ and $H_s$ are separable,
commute elementwise, and are anti-isomorphic under the antipode.
The respective separability elements are
$S(1_{(1)})\ten1_{(2)}$ and
$1_{(1)}\ten S(1_{(2)})$ (see \cite[Proposition 2.11]{BNS}).
We will also use the standard identities \cite{BNS,NV}
\begin{align}
\D(1)&\in H_s\ten H_t,\label{legs}\\
\D(z)&=\D(1)(z\ten1)\quad(z\in H_t),&
\D(z)&=(1\ten z)\D(1)\quad(z\in H_s).
\label{base-id}
\end{align}

\begin{definition}
A left integral and a right integral of $H$ are elements
$l,r\in H$, respectively, such that
\[
 xl=\eps_t(x)l,\qquad rx=r\eps_s(x)\quad(x\in H).
\]
Their spaces are denoted by $\IL(H)$ and $\IR(H)$.
A left integral is normalized if $\eps_t(l)=1$; a right
integral is normalized if $\eps_s(r)=1$.
\end{definition}

\subsection{Cartan numbers and the hybrid algebra}
Write $\A_{\R}=\R\langle1,\ii,\jj,\kk\rangle$ for the real
Cartan algebra of \cite{Ozturk}. Its multiplication is determined
by the following table, whose entry in row $x$ and column $y$ is $xy$:
\[
\begin{array}{c|rrrr}
 &1&\ii&\jj&\kk\\ \hline
 1&1&\ii&\jj&\kk\\
 \ii&\ii&1&\jj&-\kk\\
 \jj&\jj&-\jj&0&1+\ii\\
 \kk&\kk&\kk&1-\ii&0
\end{array}
\]
Put $J=\jj/\sqrt2$ and $K=\kk/\sqrt2$. Thus
\begin{equation}\label{cart}
\begin{gathered}
\ii^2=1,\qquad J^2=K^2=0,\qquad
\ii J=J=-J\ii,\qquad \ii K=-K=-K\ii,\\
JK=(1+\ii)/2,\qquad KJ=(1-\ii)/2 .
\end{gathered}
\end{equation}
The Cartan algebra over $\F$ will mean
$\A_{\F}=\F\langle1,\ii,\jj,\kk\rangle$ with these same
relations. In particular, $\A_{\C}=\C\ten_{\R}\A_{\R}$.
The central complex imaginary unit $\iu$ is distinguished from the
Cartan unit $\ii$, whose square is $1$.

\begin{lemma}\label{matrix}
The map $\rho:\A_{\F}\longrightarrow M_2(\F)$,
\[
 \rho(a+b\ii+c\jj+d\kk)=
 \begin{pmatrix}a+b&\sqrt2 c\\ \sqrt2 d&a-b\end{pmatrix},
\]
is a unital algebra isomorphism.
\end{lemma}
\begin{proof}
The images of $1,\ii,J,K$ are $I_2,E_{11}-E_{22},E_{12},E_{21}$.
Since $E_{ij}E_{kl}=\delta_{jk}E_{il}$, the images satisfy
\eqref{cart} and form a basis. In particular,
$\rho(J)\rho(K)=E_{11}=(I_2+\rho(\ii))/2$
and $\rho(K)\rho(J)=E_{22}=(I_2-\rho(\ii))/2$.
The remaining relations follow by multiplication with the two
diagonal entries $1,-1$. The map is therefore multiplicative
and bijective. This also proves associativity of the Cartan product.
\end{proof}

For comparison, let $\Hy_{\F}=\F\langle 1,g,\mu,\nu\rangle$
be the hybrid algebra \cite{Ozdemir,TC}, with
$g^2=-1$, $\mu^2=0$, $\nu^2=1$ and
$g\nu=-\nu g=g+\mu$. Its multiplication table is
\[
\begin{array}{c|rrrr}
 &1&g&\mu&\nu\\\hline
1&1&g&\mu&\nu\\
g&g&-1&1-\nu&g+\mu\\
\mu&\mu&1+\nu&0&-\mu\\
\nu&\nu&-g-\mu&\mu&1
\end{array}
\]
\begin{lemma}\label{theta}
The linear map $\Theta:\Hy_{\F}\to\A_{\F}$ determined by
\begin{equation}\label{change}
 \Theta(1)=1,\qquad \Theta(g)=K-J,\qquad
 \Theta(\mu)=2J,\qquad \Theta(\nu)=\ii
\end{equation}
is an algebra isomorphism.
\end{lemma}
\begin{proof}
Using \eqref{cart}, we have
\[
 (K-J)^2=-KJ-JK=-1,\quad
 (K-J)\ii=K+J=(K-J)+2J,\quad
 \ii(K-J)=-K-J.
\]
Also,
\[
 (K-J)2J=2KJ=1-\ii,\qquad
 2J(K-J)=2JK=1+\ii,
\]
and $2J\ii=-2J$, $\ii(2J)=2J$, $(2J)^2=0$.
These products verify the whole hybrid table. The inverse sends
$\ii$ to $\nu$, $J$ to $\mu/2$, and $K$ to $g+\mu/2$.
\end{proof}
In particular, the original Cartan coefficients are related to the
hybrid coefficients by
\[
 \Theta(x_0+x_1g+x_2\mu+x_3\nu)
 =x_0+x_3\ii+\frac{2x_2-x_1}{\sqrt2}\jj
           +\frac{x_1}{\sqrt2}\kk.
\]
No identification by corresponding positions in the two bases is
being used.

\section{A verification of the hybrid construction}
\subsection{The matrix-unit criterion}
The following elementary result provides a direct way to verify
all the identities in \eqref{w1}--\eqref{w5}. It is the familiar
pair-groupoid weak Hopf structure on a matrix algebra
\cite{BNS,NV}; for the matrix-unit description see also
\cite[Example~7.1]{Kadison}. We give its proof in the form needed for the
coordinate calculations below.

\begin{lemma}\label{criterion}
Let $H$ have a basis $e_{11},e_{12},e_{21},e_{22}$ satisfying
\begin{equation}\label{matunits}
 e_{ij}e_{kl}=\delta_{jk}e_{il},\qquad 1=e_{11}+e_{22}.
\end{equation}
The maps
\begin{equation}\label{basic}
 \D(e_{ij})=e_{ij}\ten e_{ij},\qquad
 \eps(e_{ij})=1,\qquad S(e_{ij})=e_{ji}
\end{equation}
define a weak Hopf algebra. Its counital maps are
\begin{equation}\label{base}
 \eps_t(e_{ij})=e_{ii},\qquad \eps_s(e_{ij})=e_{jj}.
\end{equation}
\end{lemma}
\begin{proof}
For each $i,j$, the coalgebra identities give
\begin{align*}
 (\D\ten\id)\D(e_{ij})
 &=e_{ij}\ten e_{ij}\ten e_{ij}
 =(\id\ten\D)\D(e_{ij}),\\
 (\eps\ten\id)\D(e_{ij})
 &=e_{ij}=(\id\ten\eps)\D(e_{ij}).
\end{align*}
Moreover, for all $i,j,k,l$,
\[
 \D(e_{ij})\D(e_{kl})
 =(e_{ij}e_{kl})\ten(e_{ij}e_{kl})
 =\delta_{jk}e_{il}\ten e_{il}=\D(e_{ij}e_{kl}).
\]
Since $\D(1)=\sum_{i=1}^2e_{ii}\ten e_{ii}$, we obtain
\begin{align*}
 (\D(1)\ten1)(1\ten\D(1))
 &=\sum_{i,k}e_{ii}\ten e_{ii}e_{kk}\ten e_{kk}\\
 &=\sum_i e_{ii}\ten e_{ii}\ten e_{ii}=\D^2(1),\\
 (1\ten\D(1))(\D(1)\ten1)
 &=\sum_{i,k}e_{ii}\ten e_{kk}e_{ii}\ten e_{kk}
 =\D^2(1).
\end{align*}
If $x=e_{ij}$, $y=e_{kl}$ and $z=e_{mn}$,
\begin{align*}
 \eps(xy_{(1)})\eps(y_{(2)}z)
 &=\eps(e_{ij}e_{kl})\eps(e_{kl}e_{mn})
 =\delta_{jk}\delta_{lm},\\
 \eps(xyz)&=\eps(\delta_{jk}\delta_{lm}e_{in})
 =\delta_{jk}\delta_{lm},\\
 \eps(xy_{(2)})\eps(y_{(1)}z)&=\delta_{jk}\delta_{lm}.
\end{align*}
This proves the weak counit identities on all basis triples.
Next, \eqref{st} yields
\[
 \eps_t(e_{ij})=\sum_k\eps(e_{kk}e_{ij})e_{kk}=e_{ii},\qquad
 \eps_s(e_{ij})=\sum_k e_{kk}\eps(e_{ij}e_{kk})=e_{jj}.
\]
Hence the antipode identities, including the third one, are
\begin{align*}
 e_{ij}S(e_{ij})&=e_{ij}e_{ji}=e_{ii}=\eps_t(e_{ij}),\\
 S(e_{ij})e_{ij}&=e_{ji}e_{ij}=e_{jj}=\eps_s(e_{ij}),\\
 S(e_{ij})e_{ij}S(e_{ij})&=e_{ji}e_{ij}e_{ji}=e_{ji}=S(e_{ij}).
\end{align*}
The identities are multilinear in their algebra arguments after
applying the linear coproduct. Verification on basis elements
therefore proves all of them.
\end{proof}

\subsection{Both parameter families on the hybrid algebra}
For precision, we consider the two families in the supplied
manuscript of Tang and Chen, related to the published work \cite{TC}.
Write $b\in\C^{\times}$ and $t\in\{\iu,-\iu\}$, and set
\begin{equation}\label{hybridbasis}
 Q=\nu-t\mu,\qquad W=g+\mu+t\nu=g+tQ,
 \qquad
 P_{\pm}=\tfrac12(1\pm Q),\quad
 U=\tfrac{\mu}{2b},\quad V=bW.
\end{equation}
Then $Q^2=1$ and $W^2=0$. For example,
\[
 Q^2=\nu^2-t(\nu\mu+\mu\nu)+t^2\mu^2=1,
 \qquad
 W^2=g^2+t(gQ+Qg)+t^2Q^2=-1+2-1=0,
\]
because $gQ+Qg=-2t$. A direct calculation gives
\[
 Q\mu=\mu,\qquad \mu Q=-\mu,\qquad
 QW=-W,\qquad WQ=W,
\]
and
\[
 UV=\tfrac12\mu(g+\mu+t\nu)=\tfrac12(1+\nu-t\mu)=P_+,
 \qquad
 VU=\tfrac12(g+\mu+t\nu)\mu=\tfrac12(1-\nu+t\mu)=P_-.
\]
Together with $P_+P_-=P_-P_+=0$, these show that
$P_+,U,V,P_-$ are matrix units. Indeed $P_++P_-=1$ and
\[
 \mu=2bU,\qquad \nu=Q+2tbU,\qquad
 g=b^{-1}V-tQ,\qquad Q=P_+-P_-.
\]
Consequently they form a basis.

The coproduct, counit and antipode in the supplied hybrid
manuscript can be written, without altering their coefficients,
as follows:
\begin{equation}\label{hyb-delta}
\begin{aligned}
 \D(1)&=\tfrac12(1\ten1+Q\ten Q),\\
 \D(g)&=bW\ten W-\tfrac t2(Q\ten1+1\ten Q),\\
 \D(\mu)&=\tfrac1{2b}\mu\ten\mu,\\
 \D(\nu)&=\tfrac12(Q\ten1+1\ten Q)+\tfrac{t}{2b}\mu\ten\mu;
\end{aligned}
\end{equation}
\begin{equation}\label{hyb-eps}
 \eps(1)=2,\quad\eps(g)=b^{-1},\quad
 \eps(\mu)=2b,\quad\eps(\nu)=2tb;
\end{equation}
\begin{equation}\label{hyb-S}
\begin{aligned}
 S(1)&=1,&S(g)&=(\tfrac1{2b^2}-1)\mu-t\nu,\\
 S(\mu)&=2b^2W,& S(\nu)&=Q+2tb^2W.
\end{aligned}
\end{equation}
For instance, the full tensor in $\D(1)$ is
\[
 \frac12 1\ten1-\frac12\mu\ten\mu
 -\frac t2(\nu\ten\mu+\mu\ten\nu)+\frac12\nu\ten\nu.
\]
In $\D(g)$ the tensor $bW\ten W$ has the nine terms obtained
by expanding $b(g+\mu+t\nu)\ten(g+\mu+t\nu)$, including
$t^2b\nu\ten\nu=-b\nu\ten\nu$.
These expressions reproduce both families with $t=\iu$ and
$t=-\iu$, respectively.

\begin{proposition}\label{verifyhyb}
For every $b\ne0$ and $t^2=-1$, the maps
\eqref{hyb-delta}--\eqref{hyb-S} are a weak Hopf structure on
$\Hy_{\C}$. Both parameter families, and all their parameter
values, are isomorphic as weak Hopf algebras.
\end{proposition}
\begin{proof}
By subtraction and addition of the formulas,
\[
 \D(Q)=\tfrac12(Q\ten1+1\ten Q),\quad
 \D(W)=bW\ten W,\quad
 \eps(Q)=0,\quad\eps(W)=b^{-1},
\]
and
$S(Q)=Q$, $S(W)=\mu/(2b^2)$.
Therefore
\begin{align*}
 \D(P_\pm)&=\tfrac12(\D(1)\pm\D(Q))
              =P_\pm\ten P_\pm,\\
 \D(U)&=U\ten U,\quad \D(V)=V\ten V,\qquad
 \eps(P_\pm)=\eps(U)=\eps(V)=1,\\
 S(P_\pm)&=P_\pm,\qquad S(U)=V,\qquad S(V)=U.
\end{align*}
Lemma~\ref{criterion} now applies. The linear identification of
the corresponding four matrix units in any two choices of the
parameters respects every map, and hence is an isomorphism.
\end{proof}
\begin{remark}\label{auditremark}
The verification concerns the TeX draft of \cite{TC} examined
for the present comparison, not a claim about errors in its
published version. Its two structure families, source and target maps,
separability tensor and stated bases of integrals are valid.
There are however incomplete or erroneous steps in the
presented calculations that should not be repeated:
\begin{enumerate}
 \item the identity $S(x_{(1)})x_{(2)}S(x_{(3)})=S(x)$ must
 be checked in addition to the first two antipode identities;
 \item in the displayed verification of the weak counit for
 $(\mu,g,\nu)$, the contribution
 $\iu b\eps(\mu g)\eps(\nu^2)$ is repeated on one side;
 the contribution $\iu b\eps(\mu\nu)\eps(g\nu)$ is repeated
 on the other side. Their repetitions should be removed:
 the spurious summands are $4\iu b-4b^2$ and
 $-4\iu b^3-2\iu b$, respectively. The common correct value is
 $\eps(\mu g\nu)=2+2\iu b$;
 \item in the separability calculation, tensor products must be
 retained, not replaced by ordinary multiplication;
 \item constructing two families does not prove that these exhaust
 the structures. Proposition~\ref{verifyhyb} in fact shows that
 they represent the same isomorphism class.
\end{enumerate}
The proof above supplies the full axiom verification. The exact
coordinate checks accompanying this work also verify the two
systems of linear equations and their integral bases in the
supplied manuscript; see Section~\ref{sec:integrals}.
\end{remark}

\section{Weak Hopf structures in Cartan coordinates}\label{sec:family}
\subsection{The coalgebra, weak compatibility and antipode}
Let $a\in\F$, $b\in\F^\times$, and put
\begin{equation}\label{cartbasis}
 q=\ii-2aJ,\qquad A=K+a\ii-a^2J,\qquad
 p_{\pm}=\tfrac12(1\pm q),\quad u=J/b,\quad v=bA.
\end{equation}
In the unnormalized Cartan symbols this is
\[
 q=\ii-\sqrt2 a\jj,\qquad
 A=\frac{\kk-a^2\jj}{\sqrt2}+a\ii,\qquad
 u=\frac{\jj}{\sqrt2 b},\quad v=bA .
\]
When $(a,b)=(t,b)$ and $t^2=-1$, the four elements
$p_+,u,v,p_-$ are precisely the images of $P_+,U,V,P_-$ in
\eqref{hybridbasis}. The following construction does not impose
$a^2=-1$.

\begin{lemma}\label{cartunit}
For all $a\in\F$ and $b\ne0$, the elements in
\eqref{cartbasis} satisfy
\begin{align}
 &q^2=1,\quad J^2=A^2=0,\quad qJ=J=-Jq,\quad qA=-A=-Aq,\label{unit-rel}\\
 &JA=p_+,\qquad AJ=p_-,\label{unit-prod}\\
 &uv=p_+,\quad vu=p_-,\quad u^2=v^2=0.\label{unit-prod2}
\end{align}
Consequently $p_+,u,v,p_-$ form matrix units of $\A_{\F}$.
\end{lemma}
\begin{proof}
By \eqref{cart}, $q^2=\ii^2-2a(\ii J+J\ii)+4a^2J^2=1$.
Also $A^2=a^2-a^2(KJ+JK)=0$.
Using $\ii K=-K$, $\ii J=J$ and $JK=(1+\ii)/2$,
\begin{align*}
 qA&=\ii K+a\ii^2-a^2\ii J-2aJK-2a^2J\ii+2a^3J^2\\
 &=-K+a-a^2J-a(1+\ii)+2a^2J=-A,\\
 Aq&=K\ii+a\ii^2-a^2J\ii-2aKJ-2a^2\ii J+2a^3J^2\\
 &=K+a+a^2J-a(1-\ii)-2a^2J=A.
\end{align*}
We have $qJ=J=-Jq$ and
\[
 JA=\tfrac12(1+\ii)-aJ=p_+,\qquad
 AJ=\tfrac12(1-\ii)+aJ=p_-.
\]
This proves \eqref{unit-rel}--\eqref{unit-prod2}.
The remaining products follow directly:
$p_+u=u=up_-$, $p_-v=v=vp_+$,
$p_-u=up_+=p_+v=vp_-=0$, and
$p_\pm^2=p_\pm$, $p_+p_-=p_-p_+=0$.
Furthermore, $q=p_+-p_-$,
$J=bu$, $\ii=q+2abu$ and $K=A-aq-a^2J=b^{-1}v-aq-a^2bu$.
The four elements span a four-dimensional space, so are a basis.
\end{proof}

\begin{theorem}\label{cart-hopf}
Define the following maps on the normalized Cartan basis
$1,\ii,J,K$:
\begin{align}
 \D(1)&=\tfrac12(1\ten1+q\ten q),\label{CD1}\\
 \D(\ii)&=\tfrac12(q\ten1+1\ten q)+\tfrac{2a}{b}J\ten J,
 \label{CDi}\\
 \D(J)&=b^{-1}J\ten J,\label{CDj}\\
 \D(K)&=b A\ten A-a\D(\ii)+\tfrac{a^2}{b}J\ten J,\label{CDk}
\end{align}
\begin{equation}\label{CEPS}
 \eps(1)=2,\qquad \eps(\ii)=2ab,\qquad
 \eps(J)=b,\qquad \eps(K)=b^{-1}-a^2b,
\end{equation}
and
\begin{align}
 S(1)&=1,\qquad S(J)=b^2 A,\label{CS1}\\
 S(\ii)&=q+2ab^2A,\label{CSi}\\
 S(K)&=b^{-2}J-aq-a^2b^2A.\label{CSk}
\end{align}
Then $(\A_{\F},\D,\eps,S)$ is a weak Hopf algebra.
In particular $\D$ is cocommutative and $S^2=\id$.
\end{theorem}
\begin{proof}
We first check the coalgebra formulas. From \eqref{CDi}
and \eqref{CDj} we obtain
\[
 \D(q)=\D(\ii)-2a\D(J)=\tfrac12(q\ten1+1\ten q),
\]
and from \eqref{CDk},
\[
 \D(A)=\D(K)+a\D(\ii)-a^2\D(J)=b A\ten A.
\]
Therefore
\[
 \D(p_\pm)=\tfrac12(\D(1)\pm\D(q))=p_\pm\ten p_\pm,
 \quad \D(u)=u\ten u,\quad \D(v)=v\ten v.
\]
By \eqref{CEPS},
\[
 \eps(q)=2ab-2ab=0,\quad
 \eps(A)=b^{-1}-a^2b+2a^2b-a^2b=b^{-1},
\]
hence $\eps(p_\pm)=\eps(u)=\eps(v)=1$.
In particular, $(\D\ten\id)\D(w)=w\ten w\ten w
=(\id\ten\D)\D(w)$ and
$(\eps\ten\id)\D(w)=w=(\id\ten\eps)\D(w)$
for every $w\in\{p_+,u,v,p_-\}$.

To see compatibility with the Cartan product, use
Lemma~\ref{cartunit}. For example,
\[
 \D(u)\D(v)=(uv)\ten(uv)=p_+\ten p_+=\D(p_+),
\]
and the product with a vanishing matrix-unit product is zero
in both tensor factors. The two weak unit equations give
\[
 \D^2(1)=p_+^{\ten3}+p_-^{\ten3}
 =(1\ten\D(1))(\D(1)\ten1)
 =(\D(1)\ten1)(1\ten\D(1)).
\]
For any three matrix units $e_{ij},e_{kl},e_{mn}$, the common
value of the three expressions in \eqref{w2} is
$\delta_{jk}\delta_{lm}$, as computed in Lemma~\ref{criterion}.
This proves both weak counit identities for all Cartan elements.

Finally, \eqref{CS1}--\eqref{CSk} give
\[
 S(q)=S(\ii)-2aS(J)=q,\qquad
 S(A)=S(K)+aS(\ii)-a^2S(J)=b^{-2}J.
\]
Thus $S(p_\pm)=p_\pm$, $S(u)=v$, $S(v)=u$.
Together with \eqref{unit-prod2}, we have
\begin{align*}
 uS(u)&=uv=p_+, & S(u)u&=vu=p_-,
 & S(u)uS(u)&=vuv=v,\\
 vS(v)&=vu=p_-, & S(v)v&=uv=p_+,
 & S(v)vS(v)&=uvu=u .
\end{align*}
For $w=p_\pm$, all three follow from $w^2=w$.
The values on the right in the first two columns are precisely
the counital maps from \eqref{base}. This verifies the three
antipode axioms. Cocommutativity and $S^2=\id$ hold on the
matrix-unit basis.
\end{proof}

For direct use in the original Cartan basis, Theorem~\ref{cart-hopf}
has the following equivalent formulas:
\begin{align}
 \D(1)&=\frac12(1\ten1+\ii\ten\ii)
       -\frac{a}{\sqrt2}(\ii\ten\jj+\jj\ten\ii)
       +a^2\jj\ten\jj,\label{raw1}\\
 \D(\ii)&=\frac12(\ii\ten1+1\ten\ii)
       -\frac{a}{\sqrt2}(\jj\ten1+1\ten\jj)
       +\frac a b\jj\ten\jj,\label{rawi}\\
 \D(\jj)&=\frac{1}{\sqrt2 b}\jj\ten\jj,\label{rawj}\\
 \D(\kk)&=\sqrt2 b A\ten A-\sqrt2 a\D(\ii)
       +\frac{a^2}{\sqrt2 b}\jj\ten\jj,\label{rawk}
\end{align}
\begin{equation}\label{rawce}
 \eps(1)=2,\qquad \eps(\ii)=2ab,\qquad
 \eps(\jj)=\sqrt2 b,\qquad
 \eps(\kk)=\sqrt2(b^{-1}-a^2b),
\end{equation}
\begin{equation}\label{rawcs}
 \begin{aligned}
 S(1)&=1,&S(\ii)&=q+2ab^2 A,\\
 S(\jj)&=\sqrt2 b^2A,&
 S(\kk)&=b^{-2}\jj-\sqrt2 a q-\sqrt2 a^2b^2 A .
 \end{aligned}
\end{equation}
Here $A=(\kk-a^2\jj)/\sqrt2+a\ii$ is explicitly a Cartan
number. Equations \eqref{raw1}--\eqref{rawcs} require no
hybrid symbols.

\begin{corollary}\label{transport}
Let $(\D_H,\eps_H,S_H)$ be either of the two families
\eqref{hyb-delta}--\eqref{hyb-S}. Under the algebra isomorphism
\eqref{change}, their transported structure maps are
\[
 \D_{\A}=(\Theta\ten\Theta)\D_H\Theta^{-1},\qquad
 \eps_{\A}=\eps_H\Theta^{-1},\qquad
 S_{\A}=\Theta S_H\Theta^{-1}.
\]
They coincide with \eqref{CD1}--\eqref{CSk} at $a=t$.
\end{corollary}
\begin{proof}
By \eqref{change} and $t^2=-1$,
$\Theta(Q)=q$, $\Theta(W)=K+J+t\ii=A$,
$\Theta(U)=u$ and $\Theta(V)=v$.
In this basis the three structure maps agree by
Proposition~\ref{verifyhyb} and Theorem~\ref{cart-hopf}.
For example,
\[
 (\Theta\ten\Theta)\D_H(\mu/2)
 =\frac1{4b}(2J\ten2J)=b^{-1}J\ten J.
\]
This also fixes the scaling of the nilpotent Cartan unit,
which cannot be obtained by simply replacing $\mu$ by $\jj$.
\end{proof}

\begin{remark}
The nonzero parameter $b$ and shear $a$ are changes of matrix-unit
coordinates. Indeed $C=1+aJ$ is invertible with inverse $1-aJ$,
and
\[
 C\ii C^{-1}=\ii-2aJ=q,\qquad CKC^{-1}=K+a\ii-a^2J=A,
 \qquad CJC^{-1}=J .
\]
After a further diagonal rescaling of the two off-diagonal
matrix units we obtain $u,v$. This explains the two-parameter
family, without regarding different parameters as different
isomorphism classes.
\end{remark}

\subsection{Target and source algebras}
\begin{proposition}\label{sourcecart}
The target and source maps of Theorem~\ref{cart-hopf} are
\begin{align}
 \eps_t(1)&=\eps_s(1)=1,\nonumber\\
 \eps_t(\ii)&=q+2abp_+, & \eps_s(\ii)&=q+2abp_-,\label{counitali}\\
 \eps_t(J)&=bp_+, & \eps_s(J)&=bp_-,\label{counitalj}\\
 \eps_t(K)&=b^{-1}p_--aq-a^2bp_+, &
 \eps_s(K)&=b^{-1}p_+-aq-a^2bp_- .\label{counitalk}
\end{align}
In particular,
\[
 (\A_{\F})_t=(\A_{\F})_s
 =\F\langle1,q\rangle
 =\F\langle 1,\ii-\sqrt2 a\jj\rangle\cong\F\oplus\F .
\]
\end{proposition}
\begin{proof}
Since $\D(1)=p_+\ten p_++p_-\ten p_-$, \eqref{st} reads
\[
 \eps_t(x)=\eps(p_+x)p_++\eps(p_-x)p_-,\qquad
 \eps_s(x)=p_+\eps(xp_+)+p_-\eps(xp_-).
\]
For example, $p_+J=J$ and $p_-J=0$ give
$\eps_t(J)=bp_+$; $Jp_-=J$ and $Jp_+=0$ yield
$\eps_s(J)=bp_-$.
Also $q=p_+-p_-$,
$\ii=q+2aJ$ and $K=b^{-1}v-aq-a^2J$.
The values on $p_+,p_-,u,v$ are
\[
\begin{array}{c|cccc}
 x&p_+&p_-&u&v\\ \hline
 \eps_t(x)&p_+&p_-&p_+&p_-\\
 \eps_s(x)&p_+&p_-&p_-&p_+
\end{array}
\]
and hence \eqref{counitali}--\eqref{counitalk} follow.
Both maps have image contained in $\F p_++\F p_-$, and
both fix $p_+$ and $p_-$. Their images are therefore equal
to this subalgebra.
\end{proof}

\begin{proposition}\label{sep-cart}
A separability idempotent for the common counital subalgebra
in Proposition~\ref{sourcecart} is
\begin{align}
 E&=p_+\ten p_++p_-\ten p_-
   =\tfrac12(1\ten1+q\ten q)\nonumber\\
  &=\tfrac12(1\ten1+\ii\ten\ii)
   -\tfrac{a}{\sqrt2}(\ii\ten\jj+\jj\ten\ii)
   +a^2\jj\ten\jj .\label{sepexp}
\end{align}
\end{proposition}
\begin{proof}
Because $S(p_\pm)=p_\pm$, both separability elements in
Section~2 equal $\D(1)=E$. For any $z=\alpha p_++\beta p_-$,
\begin{align*}
 (z\ten1)E&=\alpha p_+\ten p_++\beta p_-\ten p_-\\
 &=E(1\ten z),\qquad
 m(E)=p_+^2+p_-^2=p_++p_-=1,\qquad E^2=E .
\end{align*}
Thus \eqref{sep} holds. Substitution of $q$ gives
\eqref{sepexp}.
\end{proof}

\section{Integrals of the Cartan weak Hopf algebras}\label{sec:integrals}
In this section $\A=\A_{\F}$ is equipped with the maps of
Theorem~\ref{cart-hopf}. We first compute all integrals by solving
the defining equations, as in \cite{TC}.

\subsection{Left integrals}
\begin{theorem}\label{left}
The left integral space is
\begin{equation}\label{leftbase}
 \IL(\A)=\F\langle p_++v,\ p_-+u\rangle.
\end{equation}
In Cartan coordinates its basis may be written as
\begin{align}
 L_1&=\tfrac12 1+(\tfrac12+ab)\ii
       -\frac{a+a^2 b}{\sqrt2}\jj+\frac b{\sqrt2}\kk,\label{L1}\\
 L_2&=\tfrac12 1-\tfrac12\ii+\frac{a+b^{-1}}{\sqrt2}\jj .\label{L2}
\end{align}
\end{theorem}
\begin{proof}
Write $l=\alpha p_++\beta u+\gamma v+\delta p_-$.
Since $\eps_t$ fixes $p_\pm$, the integral condition for
the two diagonal elements is automatic. For $u$ and $v$,
\begin{align*}
 ul&=\gamma p_++\delta u,&\eps_t(u)l&=p_+l=\alpha p_++\beta u,\\
 vl&=\alpha v+\beta p_-,&\eps_t(v)l&=p_-l=\gamma v+\delta p_-.
\end{align*}
Both identities hold if and only if $\gamma=\alpha$ and
$\delta=\beta$. Thus
$l=\alpha(p_++v)+\delta(p_-+u)$,
and the two generators are independent. Expanding
\eqref{cartbasis} proves \eqref{L1} and \eqref{L2}.
\end{proof}

For a coordinate description of the equations, put
$l=k_0+k_1\ii+k_2J+k_3K$. Substitution of the inverse
change of basis in Lemma~\ref{cartunit} gives
\begin{align}
 \alpha&=k_0+k_1-ak_3,&\delta&=k_0-k_1+ak_3,\nonumber\\
 \beta&=b(2ak_1+k_2-a^2k_3),&\gamma&=k_3/b.\label{linchange}
\end{align}
Hence the complete linear system equivalent to
$xl=\eps_t(x)l$ for $x=1,\ii,J,K$ is
\begin{equation}\label{leftsys}
 \begin{cases}
 k_3/b=k_0+k_1-ak_3,\\
 b(2ak_1+k_2-a^2k_3)=k_0-k_1+ak_3.
 \end{cases}
\end{equation}
It has dimension two for all $a\in\F$ and $b\in\F^\times$. Indeed \eqref{linchange}
is an invertible coordinate change, so the two independent
equations $\gamma=\alpha$, $\beta=\delta$ prove the rank
without dividing by $1\pm ab$. This includes $ab=\pm1$ and $a=0$.
For the unnormalized basis $1,\ii,\jj,\kk$, replace
$k_2,k_3$ in \eqref{leftsys} by $\sqrt2 k_2,\sqrt2 k_3$.

\subsection{Right integrals}
\begin{theorem}\label{right}
The right integral space is
\begin{equation}\label{rightbase}
 \IR(\A)=\F\langle p_++u,\ p_-+v\rangle.
\end{equation}
In Cartan coordinates its basis is
\begin{align}
 R_1&=\tfrac12 1+\tfrac12\ii+\frac{b^{-1}-a}{\sqrt2}\jj,\label{R1}\\
 R_2&=\tfrac12 1+(ab-\tfrac12)\ii
        +\frac{a-a^2b}{\sqrt2}\jj+\frac b{\sqrt2}\kk .\label{R2}
\end{align}
\end{theorem}
\begin{proof}
Let $r=\alpha p_++\beta u+\gamma v+\delta p_-$.
The right integral equations for $p_\pm$ are automatic.
Using the source map of Proposition~\ref{sourcecart},
\begin{align*}
 ru&=\alpha u+\gamma p_-,&r\eps_s(u)&=rp_-=\beta u+\delta p_-,\\
 rv&=\beta p_++\delta v,&r\eps_s(v)&=rp_+=\alpha p_++\gamma v .
\end{align*}
They hold if and only if $\alpha=\beta$, $\gamma=\delta$.
Consequently
$r=\alpha(p_++u)+\delta(p_-+v)$.
Expanding \eqref{cartbasis} proves the stated formulas.
\end{proof}
With the same coordinate convention as \eqref{linchange}, the
two independent equations equivalent to the right integral
condition are
\begin{equation}\label{rightsys}
 \begin{cases}
 b(2ak_1+k_2-a^2k_3)=k_0+k_1-ak_3,\\
 k_3/b=k_0-k_1+ak_3 .
 \end{cases}
\end{equation}
Thus the dimension is again two, including all exceptional
values $ab=\pm1$.

\begin{corollary}\label{intnorm}
The two-sided integral space is
\[
 \IL(\A)\cap\IR(\A)=\F\langle1+u+v\rangle.
\]
All normalized left integrals and all normalized right integrals
are respectively
\begin{align*}
 l&=\alpha(p_++v)+(1-\alpha)(p_-+u),\\
 r&=\alpha(p_++u)+(1-\alpha)(p_-+v),\qquad \alpha\in\F.
\end{align*}
There is a unique normalized two-sided integral
\begin{equation}\label{haar}
 h_0=\tfrac12(1+u+v)
  =\tfrac12\left(1+ab\ii+
       \frac{b^{-1}-a^2b}{\sqrt2}\jj+
       \frac b{\sqrt2}\kk\right).
\end{equation}
It satisfies $S(h_0)=h_0$ and $h_0^2=h_0$.
\end{corollary}
\begin{proof}
The simultaneous equations $\gamma=\alpha,\ \beta=\delta$
and $\alpha=\beta,\ \gamma=\delta$ force all four coefficients
to coincide. Moreover
\[
 \eps_t(p_++v)=\eps_t(p_-+u)=1,\qquad
 \eps_s(p_++u)=\eps_s(p_-+v)=1 .
\]
The normalized formulas follow at once. Finally,
$(u+v)^2=uv+vu=1$, so
$h_0^2=(1+2(u+v)+1)/4=h_0$, and $S(u+v)=u+v$.
\end{proof}

\subsection{Comparison with the hybrid integral formulas}
For the source family $t=\iu$ (or its conjugate $t=-\iu$),
the analogous computation in the matrix-unit basis
\eqref{hybridbasis} yields
\[
 \IL(\Hy_{\C})=\C\langle P_++V,P_-+U\rangle,\qquad
 \IR(\Hy_{\C})=\C\langle P_++U,P_-+V\rangle .
\]
In the original hybrid basis, writing
$x=k_1+k_2g+k_3\mu+k_4\nu$, its coefficients on
$P_+,U,V,P_-$ are
\[
 \alpha=k_1+k_4-tk_2,\quad
 \beta=2b(k_3+tk_4),\quad
 \gamma=k_2/b,\quad\delta=k_1-k_4+tk_2 .
\]
The left equations $\gamma=\alpha$, $\beta=\delta$ imply
\[
 k_4=-k_1+(b^{-1}+t)k_2,\qquad
 k_3=(b^{-1}+t)k_1+\left(1-\frac{t}{b}-\frac1{2b^2}\right)k_2.
\]
The right equations $\alpha=\beta$, $\gamma=\delta$ imply
\[
 k_4=k_1+(t-b^{-1})k_2,\qquad
 k_3=(b^{-1}-t)k_1+\left(1+\frac{t}{b}-\frac1{2b^2}\right)k_2 .
\]
The resulting four generators are exactly those in the
supplied manuscript for $t=\iu$. In particular no extra
restriction on $b\ne0$ is needed. Equations \eqref{leftbase}
and \eqref{rightbase} map these spaces bijectively to the
Cartan algebra for $a=t$ through \eqref{change}. The normalized
integral computation applies to all parameters of our family.

\begin{example}[A real split structure]\label{splitex}
For $a=0,b=1$, one has $q=\ii$, $u=J$, $v=K$.
The formulas become
\[
\begin{array}{c|c|c|c}
 x&\D(x)&\eps(x)&S(x)\\\hline
 1&\tfrac12(1\ten1+\ii\ten\ii)&2&1\\
 \ii&\tfrac12(1\ten\ii+\ii\ten1)&0&\ii\\
 \jj&\jj\ten\jj/\sqrt2&\sqrt2&\kk\\
 \kk&\kk\ten\kk/\sqrt2&\sqrt2&\jj
\end{array}
\]
Here
\[
 \IL(\A_{\R})=\R\langle 1+\ii+\sqrt2\kk,
                         1-\ii+\sqrt2\jj\rangle,
\quad
 \IR(\A_{\R})=\R\langle 1+\ii+\sqrt2\jj,
                         1-\ii+\sqrt2\kk\rangle ,
\]
and $h_0=(1+J+K)/2$.
In particular $(\A_{\R})_s=(\A_{\R})_t=\R\langle1,\ii\rangle$.
\end{example}

\section{Classification of the Cartan weak Hopf structures}\label{sec:classification}
\subsection{The complex Cartan algebra}
Proposition~\ref{verifyhyb} and Theorem~\ref{cart-hopf} exhibit
families of formulas. The following theorem establishes their
exhaustiveness up to weak Hopf isomorphism. It also gives a
description in fixed algebra coordinates, independently of
the shear family.

\begin{theorem}\label{complexclass}
Every weak Hopf algebra structure on the fixed algebra
$\A_{\C}$ is isomorphic to the structure in Example~\ref{splitex}
over $\C$. More precisely, for any such structure there exist
matrix units $p_+,u,v,p_-$ in $\A_{\C}$ with
\[
 \D(w)=w\ten w,\qquad \eps(w)=1
 \quad(w=p_+,u,v,p_-),
 \quad S(p_\pm)=p_\pm,\quad S(u)=v,\quad S(v)=u .
\]
In particular the source and target coincide and have dimension
two, the coproduct is cocommutative and $S^2=\id$.
\end{theorem}
\begin{proof}
Identify $\A_{\C}$ with $M_2(\C)$ by Lemma~\ref{matrix}.

\smallskip\noindent\textit{Step 1. The counital subalgebras.}
By the standard weak Hopf results recalled in Section~2,
$H_t,H_s$ are commuting separable subalgebras of equal dimension,
and \eqref{legs} holds. If $\dim H_t=1$, then
$H_t=H_s=\C1$ and $\D(1)=c1\ten1$. The equations
$\D(1)^2=\D(1)$ and $(\eps\ten\id)\D(1)=1$
give $c=1$ and $\eps(1)=1$. The weak counit equation with
middle argument $1$ implies
\[
 \eps(xy)=\eps(x)\eps(y)\quad(x,y\in H).
\]
This is a unital algebra homomorphism $M_2(\C)\to\C$,
which is impossible because its kernel is a proper ideal
of a simple algebra and an injective linear map from
dimension four to dimension one cannot exist.

It follows that $H_t$ contains a nonscalar matrix $z$.
The centralizer of a nonscalar $2\times2$ complex matrix has
dimension two: in its Jordan form either the two eigenvalues
are distinct and the centralizer is diagonal, or the matrix is a
single Jordan block and its centralizer is the span of $1$ and $z$.
Since $H_s$ commutes with $z$, $\dim H_s\le2$.
Therefore $\dim H_t=\dim H_s=2$. The only two-dimensional
separable complex algebra is $\C\oplus\C$;
write $H_t=\C p_+\oplus\C p_-$ for two nonzero orthogonal
idempotents with $p_++p_-=1$. Their matrix ranks are one.
The centralizer of $H_t$ is $H_t$ itself, so
$H_s\subseteq H_t$ and equality follows from dimension.

\smallskip\noindent\textit{Step 2. The diagonal coproduct.}
Write
$E=\D(1)=\sum_{i,j\in\{+,-\}} c_{ij}p_i\ten p_j$
using \eqref{legs}. For each $i$, equation \eqref{base-id} gives
\[
 E(p_i\ten1)=\D(p_i)=(1\ten p_i)E .
\]
Comparing the coefficients on $p_i\ten p_j$ for $i\ne j$
forces $c_{ij}=0$. Since $\D(1)^2=\D(1)$,
$c_{ii}^2=c_{ii}$, while the counit equation gives
$c_{ii}\eps(p_i)=1$. Hence $c_{ii}=1$ and $\eps(p_i)=1$.
Consequently
\[
 \D(1)=p_+\ten p_++p_-\ten p_-,\qquad
 \D(p_i)=p_i\ten p_i .
\]

\smallskip\noindent\textit{Step 3. The off-diagonal coproduct.}
Choose nonzero $x\in p_+Hp_-$ and $y\in p_-Hp_+$ with
$xy=p_+$, $yx=p_-$. This is possible since, in a basis of
the two rank-one idempotents, the corners are spanned by
$E_{12}$ and $E_{21}$. By multiplicativity,
\[
 \D(x)=(p_+\ten p_+)\D(x)(p_-\ten p_-)
       \in(p_+Hp_-)\ten(p_+Hp_-)=\C(x\ten x).
\]
Hence $\D(x)=\lambda x\ten x$ for $\lambda\ne0$ by
the counit identity. Likewise $\D(y)=\eta y\ten y$
for $\eta\ne0$. Applying $\D$ to $xy=p_+$ yields
$\lambda\eta=1$. Put $u=\lambda x$, $v=\eta y$.
Then $uv=p_+$, $vu=p_-$ and
\[
 \D(u)=u\ten u,\qquad\D(v)=v\ten v,\qquad
 \eps(u)=\eps(v)=1 .
\]
Thus the four matrix units have the claimed coalgebra.

\smallskip\noindent\textit{Step 4. The antipode.}
For any of these matrix units $w=e_{ij}$, the first two
antipode equations give $wS(w)=p_i$, $S(w)w=p_j$
where $p_1=p_+$ and $p_2=p_-$. The third gives
\[
 S(w)=S(w)wS(w)=p_jS(w)=S(w)p_i .
\]
Thus $S(w)\in p_jHp_i=\C e_{ji}$; its coefficient is $1$
because $wS(w)=p_i$. This proves all formulas claimed.
Lemma~\ref{criterion} completes the identification with
Example~\ref{splitex}.
\end{proof}

\begin{corollary}[All fixed-coordinate complex structures]\label{coordinates}
All weak Hopf structures on $\A_{\C}$ can be obtained as
follows. Choose a nonscalar $q\in\A_{\C}$ satisfying $q^2=1$;
put $p_\pm=(1\pm q)/2$; choose any nonzero
$u\in p_+\A_{\C}p_-$ and the unique
$v\in p_-\A_{\C}p_+$ with $uv=p_+$. Define the maps by
\eqref{basic} with $e_{11}=p_+$, $e_{12}=u$, $e_{21}=v$,
$e_{22}=p_-$. This describes all triples $(\D,\eps,S)$;
two choices give the same triple exactly when their matrix units
agree up to the simultaneous interchange
$(p_+,u,v,p_-)\leftrightarrow(p_-,v,u,p_+)$.
\end{corollary}
\begin{proof}
The idempotents have rank one, and the two corners have
dimension one. Hence the required $v$ is unique and
satisfies $vu=p_-$. Lemma~\ref{criterion} gives sufficiency
and Theorem~\ref{complexclass} gives necessity.
To verify the equality statement, let $z=\sum_{ij}c_{ij}e_{ij}$
be a nonzero group-like element. From
\[
 \D(z)=\sum_{ij}c_{ij} e_{ij}\ten e_{ij},\qquad
 z\ten z=\sum_{ij,kl}c_{ij}c_{kl}e_{ij}\ten e_{kl}
\]
one obtains $c_{ij}^2=c_{ij}$ and
$c_{ij}c_{kl}=0$ for distinct index pairs. Thus
$z$ equals exactly one matrix unit. In particular the
group-like set is determined by $\D$.
The only idempotents in this set are the two diagonal units;
the products determine the corresponding off-diagonal units.
There are precisely the two orderings stated.
\end{proof}

A direct coordinate version of the first condition in
Corollary~\ref{coordinates} is useful. If
$q=x\ii+y\jj+z\kk$, then
\[
 q^2=(x^2+2yz)1.
\]
Every nonscalar involution has scalar part zero (by
$q^2=1$) and satisfies $x^2+2yz=1$.
Hence the possible common counital subalgebras are the spaces
$\C\langle1,q\rangle$ with $q$ on this quadric, where
$q$ and $-q$ describe the same subalgebra. For each choice
the one-dimensional corner provides the nonzero rescaling
parameter for its group-like element. The family
\eqref{cartbasis} is a shear subfamily of this full
description, not the entire set of coordinate triples.

\subsection{The real Cartan algebra: a nonsplit structure}
The complex coefficients of \eqref{hyb-delta} do not in general
give a real coproduct under \eqref{change}: already $\D(1)$
contains nonzero imaginary coefficients. The real split
family in Theorem~\ref{cart-hopf} is obtained by choosing
$a,b\in\R$, $b\ne0$. A second real model requires a
different type of counital algebra. This is supplied by the
endomorphism-algebra construction of Szlach\'anyi
\cite[Section~3.1, equations~(3.3)--(3.5)]{Szlachanyi}
for the extension $\C/\R$. We identify it explicitly in Cartan
coordinates.

Let
\begin{equation}\label{elliptic}
 h=K-J,\qquad c=\ii,\qquad w=hc=K+J.
\end{equation}
Then $h^2=-1$, $c^2=w^2=1$, $hc=-ch=w$,
$hw=-c$, $wh=c$, $cw=-h$, and $wc=h$.
The four elements $1,h,c,w$ form a real basis.

\begin{theorem}\label{realell}
The nonsplit endomorphism weak Hopf algebra
$\operatorname{End}_{\R}(\C)$ of
\cite[Section~3.1]{Szlachanyi} has the following form
in the Cartan basis \eqref{elliptic}:
\begin{align}
 \D(1)&=\tfrac12(1\ten1-h\ten h),&
 \D(h)&=\tfrac12(h\ten1+1\ten h),\label{ed1}\\
 \D(c)&=\tfrac12(c\ten c-w\ten w),&
 \D(w)&=\tfrac12(c\ten w+w\ten c),\label{ed2}\\
 \eps(1)&=2,& \eps(c)&=2,&\eps(h)&=\eps(w)=0,\label{ee}\\
 S(1)&=1,&S(h)&=h,&S(c)&=c,&S(w)&=-w.\label{es}
\end{align}
Its Cartan-coordinate formulas are
\begin{align*}
 \D(\ii)&=\tfrac12(\ii\ten\ii-(K+J)\ten(K+J)),\\
 \D(\jj)&=\tfrac1{\sqrt2}(\D(w)-\D(h)),&
 \D(\kk)&=\tfrac1{\sqrt2}(\D(w)+\D(h)),\\
 \eps(\ii)&=2,&\eps(\jj)&=\eps(\kk)=0,\\
 S(\ii)&=\ii,& S(\jj)&=-\kk,& S(\kk)&=-\jj .
\end{align*}
\end{theorem}
\begin{proof}
In the complexification, put
\[
 p_\pm=\tfrac12(1\mp\iu h),\qquad
 u=p_+c=\tfrac12(c-\iu w),\qquad
 v=p_-c=\tfrac12(c+\iu w).
\]
The relation $c h=-h c$ gives $cp_\pm=p_\mp c$.
Since $c^2=1$, we have
\[
 p_+p_-=0,\quad u^2=v^2=0,\quad
 uv=p_+c p_-c=p_+,\quad vu=p_-c p_+c=p_- .
\]
These are matrix units, and
$h=\iu(p_+-p_-)$, $c=u+v$, $w=\iu(u-v)$.
The complex weak Hopf maps of Lemma~\ref{criterion}
satisfy
\begin{align*}
 \D(1)&=p_+\ten p_++p_-\ten p_-
         =\tfrac12(1\ten1-h\ten h),\\
 \D(h)&=\iu(p_+\ten p_+-p_-\ten p_-)
         =\tfrac12(h\ten1+1\ten h),\\
 \D(c)&=u\ten u+v\ten v
         =\tfrac12(c\ten c-w\ten w),\\
 \D(w)&=\iu(u\ten u-v\ten v)
         =\tfrac12(c\ten w+w\ten c).
\end{align*}
The counit and antipode are those specified in
\eqref{ee} and \eqref{es}. Each map takes real elements
to the corresponding real tensor space or real algebra.
The weak Hopf identities hold after scalar extension by
Lemma~\ref{criterion}; since real scalar extension is
injective, they hold over $\R$ itself.
Finally $\jj=(w-h)/\sqrt2$ and $\kk=(w+h)/\sqrt2$
give the remaining displayed formulas.

To identify the known endomorphism construction, regard
$\C$ as a real vector space with ordered basis $(1,\iu)$.
Under $\rho$ in Lemma~\ref{matrix}, $h$ acts as multiplication
by $\iu$, $c$ as complex conjugation and $w=hc$ as multiplication
by $\iu$ followed by conjugation. For the field trace
$\tau(z)=2\operatorname{Re}(z)$, the trace-dual bases
$(1,\iu)$ and $(1/2,-\iu/2)$ give the separability tensor
\[
 E_0=\tfrac12(1\ten1-\iu\ten\iu)\in\C\ten_{\R}\C .
\]
Write $m(x\ten y)=xy$ and $s(z)=E_0(z\ten1)$.
The endomorphism coproduct may be expressed as $s a m$
on $\C\ten_{\R}\C$, for
$a\in\operatorname{End}_{\R}(\C)$, under the identification
of the tensor of endomorphisms with endomorphisms of the
tensor space; see \cite[Sections~3.1--3.2]{Szlachanyi}.
Indeed $(z\ten1)E_0=E_0(1\ten z)$ and $m(E_0)=1$.
In our basis this gives $\D(1)=(1\ten1-h\ten h)/2$.
Multiplication by $\iu$ and complex conjugation yield
\[
 \D(h)=(h\ten1)\D(1),\qquad
 \D(c)=\D(1)(c\ten c),\qquad
 \D(w)=\D(h)\D(c),
\]
which are precisely \eqref{ed1}--\eqref{ed2}.
The trace counit $\tau(a(1))$ gives \eqref{ee}.
The trace adjoint with respect to the real bilinear form
$(x,y)\mapsto\tau(xy)$ fixes multiplication by $\iu$ and
complex conjugation; their product reverses sign under the
adjoint since $ch=-hc$. Thus it gives exactly \eqref{es}.
This identifies the Cartan-coordinate representative with
the prior construction, rather than producing a distinct
weak Hopf algebra.
\end{proof}

\begin{proposition}\label{ellbase}
For Theorem~\ref{realell}, the target and source maps are
\[
\begin{array}{c|rrrr}
 x&1&h&c&w\\\hline
 \eps_t(x)&1&h&1&h\\
 \eps_s(x)&1&h&1&-h
\end{array}
\]
so that $(\A_{\R})_t=(\A_{\R})_s=\R\langle1,h\rangle
\cong\C$ as real algebras.
Their separability element is
\[
 E=\tfrac12(1\ten1-h\ten h).
\]
The spaces of integrals and the unique normalized two-sided
integral are the Cartan-coordinate expressions of the
endomorphism-algebra integrals in
\cite[Section~3.1, items~4--5]{Szlachanyi}:
\begin{align}
 \IL(\A_{\R})&=\R\langle1+c,w-h\rangle
                 =\R\langle1+\ii,\jj\rangle,\label{ellL}\\
 \IR(\A_{\R})&=\R\langle1+c,w+h\rangle
                 =\R\langle1+\ii,\kk\rangle,\label{ellR}\\
 h_0&=(1+c)/2=(1+\ii)/2.\label{ellh}
\end{align}
\end{proposition}
\begin{proof}
The coproduct of $1$ gives
\[
 \eps_t(x)=\tfrac12(\eps(x)1-\eps(hx)h),\qquad
 \eps_s(x)=\tfrac12(1\eps(x)-h\eps(xh)).
\]
For example, $hw=-c$, $wh=c$ give
$\eps_t(w)=h$, $\eps_s(w)=-h$. Also $h^2=-1$ yields
$\eps_t(h)=\eps_s(h)=h$ and the other entries are immediate.
The common image is the span of $1,h$ and $h^2=-1$.
The tensor $E$ satisfies
\[
 (h\ten1)E=\tfrac12(h\ten1+1\ten h)=E(1\ten h),
 \qquad m(E)=\tfrac12(1-h^2)=1,\qquad E^2=E .
\]
This proves separability; both antipode expressions give $E$
since $S(h)=h$.

For $l=\alpha+\beta h+\gamma c+\delta w$, the left
integral condition for $c$ gives $cl=l$, equivalently
$\gamma=\alpha$, $\delta=-\beta$, since
$c h=-w$ and $cw=-h$. The condition for $h$ is automatic.
For $w=hc$ it now follows that $wl=hcl=hl=\eps_t(w)l$.
Thus $l=\alpha(1+c)+\beta(h-w)$, proving \eqref{ellL}.
For $r=\alpha+\beta h+\gamma c+\delta w$, $rc=r$ gives
$\gamma=\alpha$, $\delta=\beta$. Also
$rw=r hc=-r ch=-rh=r\eps_s(w)$.
This gives \eqref{ellR}. Their intersection is the real span
of $1+c$; its normalized element is \eqref{ellh}, as claimed.
In particular $h_0$ acts on $\C$ by
$z\mapsto(z+\bar z)/2=\tau(z)/2$, the normalized trace
integral of \cite[Section~3.1]{Szlachanyi}.
All normalized left and right integrals are, respectively,
\[
 h_0+\lambda(w-h),\qquad h_0+\lambda(w+h),\qquad \lambda\in\R .
\]
Indeed $\eps_t(w-h)=\eps_s(w+h)=0$.
\end{proof}

\subsection{Real classification}
\begin{theorem}\label{realclass}
There are exactly two isomorphism classes of weak Hopf algebra
structures on the real Cartan algebra $\A_{\R}$, represented by
the pair-groupoid model in Example~\ref{splitex} and the
endomorphism model of \cite[Section~3.1]{Szlachanyi} in
Theorem~\ref{realell}. They are not
isomorphic over $\R$, but become isomorphic over $\C$.
\end{theorem}
\begin{proof}
Let $H$ be any weak Hopf algebra on $\A_{\R}$.
The complexification $H_{\C}=\C\ten_{\R}H$ is a weak Hopf
algebra on $M_2(\C)$, since the axioms are multilinear
identities preserved by scalar extension. By
Theorem~\ref{complexclass}, it has a basis of four group-like
matrix units. As in Corollary~\ref{coordinates}, these are
the only nonzero group-like elements.
The conjugation
\[
 \sigma(z\ten x)=\overline{z}\ten x
 \quad(z\in\C,\ x\in H)
\]
is a semilinear involution preserving the products and the
structure maps (with conjugation on scalars and tensor factors).
Thus it permutes the four group-like matrix units.
It must either fix the two diagonal units individually or
interchange them, as they are the only idempotents among the
four. In the first case it also fixes each off-diagonal matrix
unit, because the relation $p_+ u p_-=u$ singles out $u$.
The fixed real algebra has real basis $p_+,u,v,p_-$, with
exactly the structure maps of Example~\ref{splitex}.

In the second case, $\sigma(p_+)=p_-$,
$\sigma(u)=v$ and conversely. The fixed real algebra has
the basis
\[
 1=p_++p_-,\qquad h=\iu(p_+-p_-),\qquad
 c=u+v,\qquad w=\iu(u-v).
\]
Indeed, fixed elements have conjugate coefficients on each
interchanged pair, giving precisely this real span.
Using the matrix-unit products we obtain
\[
 h^2=-1,\quad c^2=w^2=1,\quad hc=w=-ch.
\]
The maps in this basis are exactly \eqref{ed1}--\eqref{es},
as calculated in Theorem~\ref{realell}. The real-linear
identification of this basis with \eqref{elliptic} is a
weak Hopf algebra isomorphism.

The split model has common counital subalgebra
$\R\oplus\R$ and the nonsplit model has common counital
subalgebra $\C$. A weak Hopf isomorphism preserves the
counital maps, hence induces an algebra isomorphism of their
images. The two real commutative algebras are not isomorphic:
the first has nontrivial idempotents and the second is a field.
Therefore the two classes are distinct over $\R$.
They become isomorphic over $\C$ by Theorem~\ref{complexclass}.
\end{proof}
\begin{remark}
In particular, the classification is of structures on a
fixed underlying algebra, up to weak Hopf isomorphism,
not of an arbitrary four-dimensional weak Hopf algebra.
The classification does not assume a priori that a coproduct
is cocommutative. This property follows from the matrix-unit
description after complexification.
\end{remark}

\begin{corollary}[All fixed-coordinate real structures]\label{realcoords}
In the split case, every structure on $\A_{\R}$ is obtained
by the construction of Corollary~\ref{coordinates} with
$\C$ replaced by $\R$. In the nonsplit case, every structure
is obtained from \eqref{ed1}--\eqref{es} by choosing elements
$h,c\in\A_{\R}$ satisfying
\[
 h^2=-1,\qquad c^2=1,\qquad hc=-ch
\]
and putting $w=hc$. In the latter case the possible common
counital algebras are the spaces $\R\langle1,h\rangle$ with
$h=x\ii+y\jj+z\kk$ and $x^2+2yz=-1$.
\end{corollary}
\begin{proof}
In the first case the proof of Theorem~\ref{realclass} gives
real matrix units. Conversely, a nonscalar real involution
has real one-dimensional eigenspaces for its two eigenvalues
$1,-1$, so the construction with its two corners works over
$\R$ exactly as over $\C$.
In the second case the fixed real basis in that proof
satisfies the displayed relations. Conversely, given $h$ with
$h^2=-1$, use its action on $\R^2$ through $\rho$. For any
nonzero vector $\xi$, the vectors $\xi,h\xi$ are independent
(otherwise $h$ would have a real eigenvalue). Define $c$ by
$c\xi=\xi$ and $c(h\xi)=-h\xi$. It has $c^2=1$ and
$hc=-ch$. The four elements $1,h,c,hc$ are independent:
in the basis $\xi,h\xi$, their matrices are respectively
\[
 \begin{pmatrix}1&0\\0&1\end{pmatrix},\quad
 \begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 \begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 \begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The verification of Theorem~\ref{realell} therefore applies.
Finally the scalar part of $h$ must be zero and its
vector square is $x^2+2yz$. This gives the stated quadric.
\end{proof}

\section{Weak Hopf structures over the dual-number ring}\label{sec:dual}
\subsection{Scalar extension and lifting of the coalgebra}
Let
\[
 \mathbb D=\R[\eta]/(\eta^2),\qquad
 B=\C[\eta]/(\eta^2)=\C\ten_{\R}\mathbb D,
 \qquad \A_{\mathbb D}=\mathbb D\ten_{\R}\A_{\R}.
\]
We use $\eta$ for the central dual unit to distinguish it
from the counit $\eps$ and from the hybrid nilpotent unit.
By scalar extension of Lemma~\ref{matrix},
$\A_{\mathbb D}\cong M_2(\mathbb D)$, a free
$\mathbb D$-algebra of rank four.
A weak Hopf algebra over $\mathbb D$ will mean that all
structure maps are $\mathbb D$-linear, with tensor products
over $\mathbb D$, and satisfy the coalgebra identities and
\eqref{w1}--\eqref{w5}. In particular, reduction modulo $\eta$
and scalar extension from $\mathbb D$ to $B$ preserve
these identities. We do not impose cocommutativity,
separability of the base algebras as an additional assumption,
or any specific formula for the coproduct. This problem
is different from that of classifying real-linear weak Hopf
structures on the eight-dimensional real algebra underlying
$\A_{\mathbb D}$.

The following elementary lifting result is the key step.
It is a special case of lifting orthogonal idempotents
modulo a nilpotent ideal (see \cite[Appendix D.7]{AM}).
We give the short square-zero argument explicitly.

\begin{lemma}\label{liftprod}
Let $T$ be a finite free unital associative $B$-algebra.
Suppose $T/\eta T\cong\C^m$ as a unital algebra,
with its $m$ coordinate idempotents $\bar e_\alpha$.
Then these idempotents lift uniquely to idempotents
$e_\alpha\in T$, and
\[
 1_T=\sum_{\alpha=1}^m e_\alpha,\qquad
 e_\alpha e_\beta=\delta_{\alpha\beta}e_\alpha,\qquad
 T=\bigoplus_{\alpha=1}^m Be_\alpha\cong B^m .
\]
\end{lemma}
\begin{proof}
First let $a\in T$ lift an idempotent in the quotient.
Write $r=a^2-a\in\eta T$, so $ar=ra$ and $r^2=0$.
Put
\[
 e=a+(1-2a)r .
\]
Direct multiplication, using $(2a-1)^2=1+4r$, gives
\[
 e^2-e=r+(2a-1)(1-2a)r+(1-2a)^2r^2
       =r-(1+4r)r=0.
\]
Thus $e$ lifts the given idempotent. Having chosen several
orthogonal lifts with sum $f$, make the next lift in the
corner $(1-f)T(1-f)$, whose identity is $1-f$, by the
same formula. The corner maps onto the corresponding
corner of the quotient. The final complementary idempotent
gives a complete orthogonal system with sum $1_T$.

For these lifts decompose
$T=\bigoplus_{\alpha,\beta}e_\alpha Te_\beta$.
Each corner is a direct summand as a $B$-module:
the projection $x\mapsto e_\alpha xe_\beta$ is $B$-linear.
In particular its reduction is
$\bar e_\alpha(T/\eta T)\bar e_\beta$.
If $\alpha\ne\beta$ this reduction is zero, whence
$e_\alpha Te_\beta=\eta(e_\alpha Te_\beta)=0$ by
$\eta^2=0$. For a diagonal corner, every
$x\in e_\alpha Te_\alpha$ has reduction
$\bar x=c\bar e_\alpha$ for some $c\in\C$.
Thus $x-ce_\alpha\in\eta(e_\alpha Te_\alpha)$;
write it $\eta y$. Reducing $y$ once more yields
$y-c'e_\alpha\in\eta(e_\alpha Te_\alpha)$, so
$x=(c+\eta c')e_\alpha$. Also, $b e_\alpha=0$ implies
$b=0$: at least one coordinate of $e_\alpha$ in a free
$B$-basis of $T$ is a unit, because $\bar e_\alpha\ne0$.
We have therefore proved $T=\bigoplus_\alpha Be_\alpha$,
with coordinatewise multiplication. Finally, $B$ is a
local ring whose scalar idempotents are precisely $0,1$.
In $B^m$, an idempotent reducing to $\bar e_\alpha$ must
have the same coordinate values $0,1$ as $e_\alpha$.
This proves uniqueness of each lift.
\end{proof}

\begin{theorem}[Rigidity over dual numbers]\label{dualityrigidity}
Let $H=(\A_{\mathbb D},\D,\eps,S)$ be any weak Hopf algebra
over $\mathbb D$ in the sense defined above. Denote its reduction
by $H_0=H/\eta H$. There is a unique $\mathbb D$-linear
weak Hopf algebra isomorphism
\[
 \Phi:\mathbb D\ten_{\R}H_0\longrightarrow H
\]
whose reduction is the identity on $H_0$.
Consequently the reduction map on isomorphism classes is a bijection,
with inverse scalar extension. There are exactly two isomorphism
classes on the fixed algebra $\A_{\mathbb D}$: the scalar extensions
of Example~\ref{splitex} and Theorem~\ref{realell}.
\end{theorem}
\begin{proof}
Write $H_B=B\ten_{\mathbb D}H$ and
$H_{0,\C}=\C\ten_{\R}H_0$.
Then $H_B$ is a free $B$-algebra of rank four, and its
special fiber is $H_{0,\C}$. By Theorem~\ref{complexclass},
there are four group-like matrix units $\bar e_{ij}$
in $H_{0,\C}$, $1\le i,j\le 2$, with products and maps
given by \eqref{matunits} and \eqref{basic}.

\smallskip\noindent\textit{Step 1. Lifting group-like elements.}
Consider $T=\operatorname{Hom}_B(H_B,B)$, with the convolution
multiplication
\[
 (f*g)(x)=(f\ten g)\D(x),\qquad 1_T=\eps .
\]
Coassociativity and the counit identities make this an
associative unital $B$-algebra. Since $H_B$ is free of
rank four, reduction gives
$T/\eta T\cong\operatorname{Hom}_{\C}(H_{0,\C},\C)$.
Let $\bar f_{ij}$ be the linear dual basis to $\bar e_{ij}$.
As $\D(\bar e_{ij})=\bar e_{ij}\ten\bar e_{ij}$,
\[
 \bar f_{ij}*\bar f_{kl}
   =\delta_{ik}\delta_{jl}\bar f_{ij},\qquad
 \overline{\eps}=\sum_{i,j}\bar f_{ij}.
\]
Thus the quotient is $\C^4$. By Lemma~\ref{liftprod},
the $\bar f_{ij}$ have unique lifts $f_{ij}$ forming a
basis of $T$ with these same convolution products.
Let $g_{ij}\in H_B$ be the corresponding dual basis,
so $f_{kl}(g_{ij})=\delta_{ki}\delta_{lj}$.
For each $i,j,k,l,r,s$,
\[
 (f_{kl}\ten f_{rs})\D(g_{ij})
  =(f_{kl}*f_{rs})(g_{ij})
  =\delta_{kr}\delta_{ls}\delta_{ki}\delta_{lj}.
\]
Since the tensors of the $f_{ij}$ form a dual basis,
\begin{equation}\label{dualgl}
 \D(g_{ij})=g_{ij}\ten g_{ij},\qquad
 \eps(g_{ij})=\sum_{k,l}f_{kl}(g_{ij})=1.
\end{equation}
The elements $g_{ij}$ reduce to $\bar e_{ij}$.
Moreover these are the only nonzero solutions of
$\D(x)=x\ten x$. Indeed writing $x=\sum b_{ij}g_{ij}$,
coefficient comparison gives
$b_{ij}^2=b_{ij}$ and $b_{ij}b_{kl}=0$ for
$(i,j)\ne(k,l)$. Since $B$ is local, the coefficients
are $0$ or $1$ and at most one equals $1$.
In particular each group-like element of the special
fiber has exactly one group-like lift.

\smallskip\noindent\textit{Step 2. The products and the antipode.}
For arbitrary indices, multiplicativity gives
\[
 \D(g_{ij}g_{kl})=
 (g_{ij}g_{kl})\ten(g_{ij}g_{kl}).
\]
By Step 1, the product is either zero or one $g_{rs}$.
Reduction now determines it uniquely, giving
\[
 g_{ij}g_{kl}=\delta_{jk}g_{il},\qquad
 g_{11}+g_{22}=1.
\]
The unit identity also follows by multiplying the sum
on either side of every basis element. Formula \eqref{st}
gives $\eps_t(g_{ij})=g_{ii}$ and $\eps_s(g_{ij})=g_{jj}$.
By the first two antipode identities,
\[
 g_{ij}S(g_{ij})=g_{ii},\qquad
 S(g_{ij})g_{ij}=g_{jj}.
\]
The third yields
\[
 S(g_{ij})=S(g_{ij})g_{ij}S(g_{ij})
          =g_{jj}S(g_{ij})=S(g_{ij})g_{ii}.
\]
Hence $S(g_{ij})\in g_{jj}H_Bg_{ii}=B g_{ji}$.
Its coefficient is one by the first identity.
Thus $S(g_{ij})=g_{ji}$.
The $B$-linear map sending each constant matrix unit
$1\ten\bar e_{ij}$ in $B\ten_\C H_{0,\C}$ to $g_{ij}$
is a weak Hopf algebra isomorphism $\Phi_B$.
By Step 1 it is the unique such isomorphism reducing
to the identity on $H_{0,\C}$.

\smallskip\noindent\textit{Step 3. Real descent.}
Let $\sigma$ denote conjugation on the central complex
coefficient in $B=\mathbb D+\iu\mathbb D$.
It fixes $\eta$. The conjugation on $H_B$ and on
$B\ten_\C H_{0,\C}$ preserves the products and structure
maps semilinearly. On the special fiber it permutes the
matrix units, by the argument in Theorem~\ref{realclass}.
If $\sigma(\bar e_{ij})=\bar e_{kl}$, the element
$\sigma(g_{ij})$ is group-like and reduces to $\bar e_{kl}$.
Uniqueness in Step 1 shows
$\sigma(g_{ij})=g_{kl}$. Hence
\[
 \sigma\Phi_B(1\ten\bar e_{ij})
    =g_{kl}=\Phi_B(\sigma(1\ten\bar e_{ij})).
\]
Semilinearity extends the equality to every element.
Taking fixed elements therefore gives $\Phi$ over
$\mathbb D$: in $B$-extensions of free $\mathbb D$-modules
the conjugation-fixed submodule is exactly the original
$\mathbb D$-module. Its inverse descends as well.
Compatibility of the maps over $B$ implies compatibility
over $\mathbb D$, since extension to $B$ is faithful,
and the reduction of $\Phi$ is the identity.
An alternative isomorphism with this reduction would
extend to one over $B$, contradicting uniqueness of $\Phi_B$.

Theorem~\ref{realclass} gives the two possibilities for $H_0$.
Their scalar extensions exist because the defining identities
are preserved under extension. If they were isomorphic over
$\mathbb D$, reduction would give a real weak Hopf isomorphism
between the two distinct real classes. This proves the classification.
\end{proof}

\subsection{Explicit invariants and first-order change of coordinates}
\begin{corollary}\label{dualbase}
In the two classes of Theorem~\ref{dualityrigidity} the
common counital subalgebra, the ranks of the integral modules
and the antipode are as follows:
\[
\begin{array}{c|cc}
 &\text{split}&\text{nonsplit}\\\hline
 H_t=H_s&\mathbb D\oplus\mathbb D&B\\
 \operatorname{rank}_{\mathbb D}\IL(H)&2&2\\
 \operatorname{rank}_{\mathbb D}\IR(H)&2&2\\
 \operatorname{rank}_{\mathbb D}(\IL(H)\cap\IR(H))&1&1\\
 S^2&\id&\id
\end{array}
\]
Here the symbol $B$ in the nonsplit case denotes the
$\mathbb D$-algebra $\mathbb D[h]/(h^2+1)$.
The coproduct is cocommutative in both cases.
Each class has a unique normalized two-sided integral.
\end{corollary}
\begin{proof}
For the split representative use the matrix-unit formulas
over $\mathbb D$ and replace real coefficients by elements
of $\mathbb D$. For instance $e_{ij}l=\eps_t(e_{ij})l=e_{ii}l$ requires
the two rows of $l$ to be equal if written with the
matrix units; equivalently the coefficient of $e_{jk}$
equals that of $e_{ik}$ for every $k$.
Thus the left generators, in the convention of
\eqref{base}, are $e_{11}+e_{21}$ and $e_{12}+e_{22}$,
and the right generators are $e_{11}+e_{12}$ and
$e_{21}+e_{22}$. The normalized two-sided integral is
$\frac12(e_{11}+e_{12}+e_{21}+e_{22})$.
In the nonsplit representative, formulas
\eqref{ellL}--\eqref{ellh} and their proofs extend
unchanged to $\mathbb D$, giving
\[
 \IL(H)=\mathbb D\langle1+c,w-h\rangle,\quad
 \IR(H)=\mathbb D\langle1+c,w+h\rangle,\quad
 h_0=(1+c)/2.
\]
All the assertions now follow by transport through $\Phi$;
in particular no new nilpotent integral directions arise
beyond the scalar multiples of the real integral basis.
\end{proof}

The rigidity theorem does not say that the coordinate
formulas have zero infinitesimal terms. It says that such
terms can be removed by a unique change of coordinates
reducing to the identity. The next result makes this explicit.

\begin{corollary}[All infinitesimal structures with fixed reduction]
\label{infinitesimal}
Fix a real weak Hopf structure $(\D_0,\eps_0,S_0)$
on $\A_{\R}$ and keep multiplication on
$\A_{\mathbb D}$ fixed. Write a $\mathbb D$-linear lift
in the form
\[
 \D=\D_0+\eta\D_1,\qquad
 \eps=\eps_0+\eta\eps_1,\qquad S=S_0+\eta S_1.
\]
It satisfies the weak Hopf identities if and only if
there exists $z\in\A_{\R}$ such that, for
$d_z(x)=[z,x]=zx-xz$,
\begin{align}
 \D_1&=(d_z\ten\id+\id\ten d_z)\D_0-\D_0d_z,\label{defD}\\
 \eps_1&=-\eps_0 d_z,\label{defeps}\\
 S_1&=d_z S_0-S_0 d_z.\label{defS}
\end{align}
The element $z$ is unique modulo $\R1$. Thus the lifts in
fixed coordinates are parametrized by the three-dimensional
real space of Cartan vector parts.
\end{corollary}
\begin{proof}
By Theorem~\ref{dualityrigidity} there is a unique
algebra automorphism $\Phi$ reducing to the identity
that transports the constant structure to the given lift.
Write $\Phi=\id+\eta d$ for a real-linear map
$d:\A_{\R}\to\A_{\R}$. Since $\eta^2=0$,
multiplicativity of $\Phi$ is equivalent to
\[
 d(xy)=d(x)y+xd(y).
\]
In particular $d(1)=0$ and $d$ is a derivation.
Under the matrix realization $\rho$ every such derivation
is inner; the following elementary calculation shows this.
With standard matrix units $E_{ij}$ put
$z=\sum_{i=1}^2 d(E_{i1})E_{1i}$. Then
\[
 zE_{kl}=d(E_{k1})E_{1l},\qquad
 E_{kl}z=\sum_i
 (d(E_{kl}E_{i1})-d(E_{kl})E_{i1})E_{1i}
       =d(E_{k1})E_{1l}-d(E_{kl}).
\]
Thus $d(E_{kl})=[z,E_{kl}]$ on every matrix unit.
The center consists of scalar matrices, so $z$ is
determined modulo scalars.
The automorphism and its inverse are
\[
 \Phi(x)=(1+\eta z)x(1-\eta z)=x+\eta d_z(x),
 \qquad \Phi^{-1}=\id-\eta d_z .
\]
Expanding
\[
 \D=(\Phi\ten\Phi)\D_0\Phi^{-1},\qquad
 \eps=\eps_0\Phi^{-1},\qquad S=\Phi S_0\Phi^{-1}
\]
and using $\eta^2=0$ proves
\eqref{defD}--\eqref{defS}.
Conversely any $z$ defines an invertible $\mathbb D$-algebra
map $\Phi$ by this formula, so transportation of the constant
structure satisfies all the identities. If two choices
give the same lift, uniqueness of the isomorphism reducing
to the identity gives the same derivation, hence their
difference is scalar. Each scalar class has a unique
traceless representative under $\rho$, which in Cartan
coordinates is exactly its vector part.
\end{proof}

\begin{example}
Take the standard split matrix units
$p_\pm=(1\pm\ii)/2,\ u=J,\ v=K$, and use $z=J$.
Since
\[
 [J,p_+]=-J,\quad [J,p_-]=J,\quad
 [J,J]=0,\quad [J,K]=\ii ,
\]
the lifted group-like units are
\[
 g_+=p_+-\eta J,\quad g_-=p_-+\eta J,\quad
 g_u=J,\quad g_v=K+\eta\ii .
\]
The new coproduct and antipode, for example on $p_+$, give
\begin{align*}
 \D(p_+)&=p_+\ten p_+
 +\eta\big(J\ten J-J\ten p_+-p_+\ten J\big),\\
 \eps(p_+)&=1+\eta,\qquad S(p_+)=p_++\eta(K-J).
\end{align*}
Indeed $p_+=g_++\eta g_u$ and the four lifts have the
maps in \eqref{dualgl}. This is a genuinely different
formula on the fixed Cartan basis, but not a new
weak Hopf isomorphism class. The inverse coordinate
change is conjugation by $1-\eta J$.
\end{example}

\section{Central simple algebras and higher Cartan matrices}\label{sec:higher}
The identification $\A_{\R}\cong M_2(\R)$ invites a more general
question: which central simple algebras admit a weak Hopf structure,
and what changes when the matrix size increases? We answer this
question by using the counital action and the Frobenius system of
the target algebra. These are classical ingredients of weak
bialgebra theory \cite[Lemma~4.1, Proposition~4.2 and Theorem~5.1]{Schauenburg}.
The endomorphism construction below also extends
the field-extension model of \cite[Section~3.1]{Szlachanyi}.
For a simple noncommutative base the construction belongs to
the minimal weak Hopf theory of Nikshych \cite[Proposition~3.4]{Nikshych}.
Our purpose here is to derive an explicit classification criterion
on a \emph{fixed central simple algebra}, apply it to Cartan matrix
algebras, and compare their first-order structures with Section~\ref{sec:dual}.

\subsection{A splitting obstruction and the counital action}

\begin{theorem}\label{central-simple}
Let $\F$ be a field and let $H$ be a finite-dimensional central
simple $\F$-algebra carrying a weak bialgebra structure (the
identities in Definition~2.1 not involving $S$). Then $H$ is
split. More precisely, with $B=H_t$, the map
\begin{equation}\label{higher-act}
 \rho_B:H\longrightarrow\operatorname{End}_{\F}(B),
 \qquad \rho_B(h)(x)=\eps_t(hx)
\end{equation}
is an algebra isomorphism. In particular, if $H\cong M_n(\F)$,
then $\dim_{\F}B=n$.
\end{theorem}
\begin{proof}
We use the following standard counital identities, valid already
for a weak bialgebra \cite[(4.8)--(4.10), Lemma~4.1]{Schauenburg}:
\begin{align}
 \eps(gh)&=\eps(g\eps_t(h)),&
 \eps_t(gh)&=\eps_t(g\eps_t(h)),\label{higher-cnt1}\\
 \eps_t(xh)&=x\eps_t(h) \quad(x\in H_t),&
 \eps_t|_{H_s}&:H_s\xrightarrow{\ \cong\ }H_t^{\mathrm{op}} .
 \label{higher-cnt2}
\end{align}
Equivalently, the last map is an anti-isomorphism onto $H_t$; $H_s$ commutes with
$H_t$. For $g,h\in H$ and $x\in B$ we have
\[
 \rho_B(g)\rho_B(h)(x)
 =\eps_t(g\eps_t(hx))=\eps_t(ghx)=\rho_B(gh)(x).
\]
Also $\rho_B(1)=\id_B$. For $b\in B$ and $c\in H_s$,
\[
 \rho_B(b)(x)=bx,\qquad
 \rho_B(c)(x)=\eps_t(cx)=\eps_t(xc)=x\eps_t(c).
\]
Write $L_b(x)=bx$ and $R_b(x)=xb$. Hence $\rho_B(H)$
contains all $L_b$ and $R_b$, $b\in B$.

If $T\in\operatorname{End}_H(B)$, then
\[
 T(x)=T(L_x(1))=xT(1),\qquad
 T(x)=T(R_x(1))=T(1)x .
\]
Consequently $T(1)\in Z(B)$ and evaluation at $1$ embeds
$\operatorname{End}_H(B)$ into the commutative algebra $Z(B)$.
In particular $\operatorname{End}_H(B)$ is commutative.

By the Artin--Wedderburn theorem write $H\cong M_r(D)$, where
$D$ is a finite-dimensional central division algebra over $\F$.
Its unique simple left module is $V=D^r$ and
$B\cong V^{\oplus m}$ as a left $H$-module, for some $m\ge1$.
Thus
\[
 \operatorname{End}_H(B)\cong M_m(D^{\mathrm{op}}).
\]
Commutativity forces $m=1$ and $D$ commutative. Since
$Z(D)=\F$, this gives $D=\F$. Hence $\dim_{\F} B=r$.
The unital representation $\rho_B$ has a proper two-sided kernel,
which is zero by simplicity of $H$. Both sides of
\eqref{higher-act} have dimension $r^2$, so $\rho_B$ is an
isomorphism.
\end{proof}

\begin{corollary}\label{quaternion-obstruction}
The real Hamilton quaternion division algebra $\mathbb H$,
and more generally $M_r(\mathbb H)$ for every $r\ge1$, admits
no real weak bialgebra structure, hence no real weak Hopf
structure. In contrast, split quaternions, hybrid numbers and
Cartan numbers all admit the real structures of
Theorem~\ref{realclass}.
\end{corollary}
\begin{proof}
The centre of $M_r(\mathbb H)$ is $\R$, and its division
algebra in the Artin--Wedderburn decomposition is $\mathbb H$,
not $\R$. Theorem~\ref{central-simple} applies. The last
assertion follows by transport through the isomorphisms with
$M_2(\R)$ established in Section~2 (the usual split-quaternion
representation uses the matrices
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
as anticommuting generators).
\end{proof}

\subsection{Endomorphism reconstruction and classification}

For a finite-dimensional unital algebra $B$ over $\F$, call
$(\phi,e)$ a normalized Frobenius system if $\phi:B\to\F$
is linear and $e=\sum_i u_i\ten v_i\in B\ten B$ satisfies
\begin{align}
 \sum_i u_i\phi(v_i x)&=x=\sum_i\phi(xu_i)v_i,
 \label{higher-frob}\\
 \sum_i xu_i\ten v_i&=\sum_i u_i\ten v_i x,\qquad
 \sum_i u_i v_i=1 \quad(x\in B).\label{higher-norm}
\end{align}
In particular $e$ is a separability element of $B$ and
the form $(x,y)\mapsto\phi(xy)$ is nondegenerate.
The tensor $e$ is uniquely determined by $\phi$.
The Nakayama automorphism $\nu$ is determined by
$\phi(xy)=\phi(y\nu(x))$; nondegeneracy gives its existence,
invertibility and multiplicativity. Indeed, for all $x,y,z$,
\[
 \phi(z\nu(xy))=\phi(xyz)=\phi(yz\nu(x))
 =\phi(z\nu(x)\nu(y)).
\]
Taking $y=1$ in its defining identity gives $\phi\circ\nu=\phi$.
We use the maps
\begin{equation}\label{higher-ms}
 m(x\ten y)=xy,\qquad s(x)=\sum_i xu_i\ten v_i
                       =\sum_i u_i\ten v_i x .
\end{equation}

\begin{theorem}\label{higher-reconstruct}
Let $(B,\phi,e)$ be as above. On $H=\operatorname{End}_{\F}(B)$
with composition as multiplication, define
\begin{equation}\label{higher-formulas}
 \D(f)=s f m,\qquad \eps(f)=\phi(f(1)),\qquad
 \phi(x S(f)(y))=\phi(f(x)y).
\end{equation}
Here $H\ten H$ is identified with
$\operatorname{End}_{\F}(B\ten B)$.
These maps make $H$ a weak Hopf algebra, with
\begin{equation}\label{higher-base}
 H_t=\{L_b:b\in B\},\qquad H_s=\{R_b:b\in B\},
 \qquad \eps_t(f)=L_{f(1)},\qquad
 \eps|_{H_t}(L_b)=\phi(b).
\end{equation}
Every finite-dimensional central simple weak bialgebra is
isomorphic to this construction for $B=H_t$ with
$\phi=\eps|_B$. In particular it automatically admits an
antipode. Two constructions are isomorphic as weak Hopf
algebras if and only if their pairs $(B,\phi)$ are isomorphic,
where an isomorphism $\theta:B\to B'$ of pairs means that
$\phi'\theta=\phi$.
\end{theorem}
\begin{proof}
\textit{Construction.}
The formulas are well defined by nondegeneracy and by the
identification of endomorphism tensor products. From
\eqref{higher-frob}--\eqref{higher-norm},
\[
 ms=\id_B,\qquad
 (\phi\ten\id)s=\id_B=(\id\ten\phi)s,\qquad
 P:=\D(1_H)=sm,\quad P^2=P .
\]
For example,
\[
 (s\ten\id)s(x)
 =\sum_i s(xu_i)\ten v_i
 =\sum_{i,j} xu_j\ten v_j u_i\ten v_i
 =(\id\ten s)s(x).
\]
It follows that $\D(fg)=sfgm=sfms gm=\D(f)\D(g)$ and
\[
 (\D\ten\id)\D(f)=(s\ten\id)s f m(m\ten\id)
 =(\id\ten s)s f m(\id\ten m)=(\id\ten\D)\D(f).
\]
These equalities follow first on elementary endomorphism tensors,
then by linearity. Evaluating the two coalgebra counit equations
at $x\in B$ gives
\[
 (\phi\ten\id)\D(f)(1\ten x)=f(x)
 =(\id\ten\phi)\D(f)(x\ten1).
\]
Similarly, the first weak counit equation follows from
\begin{align*}
 \eps(fg_{(1)})\eps(g_{(2)}h)
 &= (\phi f\ten\phi)\D(g)(1\ten h(1))\\
 &= (\phi f\ten\phi)s g(h(1))
 =\phi(fgh(1)).
\end{align*}
The second expression $\eps(fg_{(2)})\eps(g_{(1)}h)$
is $(\phi\ten\phi f)\D(g)(h(1)\ten1)$ and has the same value.
For $x,y,z\in B$, both products
$(P\ten1)(1\ten P)$ and $(1\ten P)(P\ten1)$ act by
\[
 x\ten y\ten z\longmapsto
 \sum_{i,j} xu_i\ten v_i y u_j\ten v_j z.
\]
This is also $((s\ten\id)s)m(m\ten\id)(x\ten y\ten z)$
by \eqref{higher-ms}, proving the weak unit identities.

To verify the antipode, write
\[
 T_{a,b}(x)=a\phi(bx) \quad(a,b,x\in B).
\]
These endomorphisms span $H$ and
$T_{a,b}T_{c,d}=\phi(bc)T_{a,d}$.
The adjoint in \eqref{higher-formulas} satisfies
\begin{align}
 S(T_{a,b})&=T_{\nu(b),a},\label{higher-ST}\\
 \D(T_{a,b})&=\sum_{i,j}T_{a u_i,\nu^{-1}(u_j)b}
                               \ten T_{v_i,v_j}.\label{higher-DT}
\end{align}
Indeed $\phi(T_{a,b}(x)y)=\phi(bx)\phi(ay)
=\phi(x\nu(b))\phi(ay)$, and the coproduct formula follows
by expanding $\phi(bxy)=\sum_j\phi(bxu_j)\phi(v_j y)$.
In the latter identity
$\phi(bxu_j)=\phi(\nu^{-1}(u_j)bx)$.
We also have the twisted dual-basis equality
\[
 \sum_i u_i\ten v_i=\sum_i\nu(v_i)\ten u_i .
\]
To see this, contract the second factor of the right tensor
with $y\mapsto\phi(yx)$: the result is
$\nu(\sum_i v_i\phi(\nu^{-1}(x)u_i))=x$,
which is the same contraction of the left tensor.
It follows that
$\sum_i\nu(v_i)u_i=1=\sum_i v_i\nu^{-1}(u_i)$.

Since $P=\sum_i R_{u_i}\ten L_{v_i}$,
the counital maps on the spanning operators are
\[
 \eps_t(T_{a,b})=\phi(b)L_a,\qquad
 \eps_s(T_{a,b})=\phi(a)R_{\nu(b)} .
\]
For example, for arbitrary $f$,
$\eps_t(f)=\sum_i\phi(f(1)u_i)L_{v_i}=L_{f(1)}$,
and
$\eps_s(T_{a,b})=\phi(a)\sum_i\phi(b v_i)R_{u_i}
=\phi(a)R_{\nu(b)}$.
Both maps have the full images in \eqref{higher-base},
by nondegeneracy of $\phi$. For brevity let $T=T_{a,b}$.
Using \eqref{higher-DT}, for $x\in B$,
\begin{align*}
 \sum T_{(1)}S(T_{(2)})(x)
 &=\sum_{i,j}a u_i\phi(\nu^{-1}(u_j)b\nu(v_j))
                      \phi(v_i x)\\
 &=a x\phi\Big(\sum_j v_j\nu^{-1}(u_j)b\Big)
 =\phi(b)ax=\eps_t(T)(x),\\
 \sum S(T_{(1)})T_{(2)}(x)
 &=\sum_{i,j}u_j\nu(b)\phi(a u_i v_i)\phi(v_j x)\\
 &=\phi(a)x\nu(b)=\eps_s(T)(x).
\end{align*}
Using coassociativity and the second identity just proved,
the third antipode expression is $(\eps_s*S)(T)$, with
$*$ denoting convolution:
\begin{align*}
 (\eps_s*S)(T)(x)
 &=\sum_{i,j}\phi(a u_i)\nu(v_j)u_j\nu(b)\phi(v_i x)\\
 &=\nu(b)\phi(ax)=S(T)(x).
\end{align*}
This proves all three antipode identities. These computations
also prove the construction over a commutative ring if $B$ is
finite free and the two Frobenius identities hold over that ring.

\smallskip\noindent
\textit{Reconstruction.}
Start with a central simple weak bialgebra $H$. By
Theorem~\ref{central-simple}, identify $H$ with
$\operatorname{End}_{\F}(B)$ using $\rho_B$.
By \cite[Proposition~4.2]{Schauenburg},
\[
 \phi=\eps|_B,\qquad
 e=(\eps_t\ten\id)\D(1)
\]
is a normalized Frobenius system. In the endomorphism realization
$\D(1)$ acts as $sm$ because its first and second factors act by
right and left multiplication, respectively. For any $h\in H$
and $x,y\in B$ we have
\begin{align*}
 \sum \eps_t(h_{(1)}x)\eps_t(h_{(2)}y)
 &=\eps_t\Big(\sum \eps_t(h_{(1)}x)h_{(2)}y\Big)\\
 &=\eps_t(hxy).
\end{align*}
Here the first equality uses \eqref{higher-cnt2} and the
second uses $hx=\sum\eps_t(h_{(1)}x)h_{(2)}$ for
$x\in H_t$ (see \cite[(4.9)--(4.10)]{Schauenburg}).
Thus $m\D(h)=\rho_B(h)m$ as endomorphism actions.
Since $\D(h)=\D(1)\D(h)$, it follows that
$\D(h)=s\rho_B(h)m$. Also
$\eps(h)=\eps(\eps_t(h))=\phi(\rho_B(h)(1))$ by
\eqref{higher-cnt1}. The coproduct and counit are exactly
\eqref{higher-formulas}; the antipode exists by the first part.

Finally, an isomorphism of weak Hopf algebras preserves
$\eps_t$, its image $B$, and $\eps|_B=\phi$. Conversely,
a pair isomorphism $\theta$ carries $e$ to $e'$ by uniqueness
of the dual tensor and intertwines multiplication and $s$.
Hence $f\mapsto\theta f\theta^{-1}$ preserves all the maps
in \eqref{higher-formulas}, including the adjoint.
\end{proof}

\begin{corollary}\label{higher-integrals}
In the endomorphism structure of Theorem~\ref{higher-reconstruct},
\begin{align*}
 \IL(H)&=\{T_{1,b}:b\in B\},&
 \IR(H)&=\{T_{a,1}:a\in B\},&
 \IL(H)\cap\IR(H)&=\F T_{1,1}.
\end{align*}
The left and right integral dimensions equal $\dim B$.
A normalized two-sided integral exists precisely when
$\phi(1)\ne0$, and is then uniquely $\phi(1)^{-1}T_{1,1}$.
\end{corollary}
\begin{proof}
For a left integral $l$ the equality $fl=L_{f(1)}l$
for all $f\in H$ implies $f(l(x))=0$ whenever $f(1)=0$.
Intersecting the kernels of all such endomorphisms gives
$l(x)\in\F 1$. Conversely every map with image in $\F 1$
satisfies the left integral equation. Nondegeneracy
identifies these maps with $T_{1,b}$. The adjoint is an
anti-automorphism interchanging the left and right integral
equations, so \eqref{higher-ST} gives the right integrals.
Their intersection consists of multiples of $T_{1,1}$:
if $T_{a,1}$ has image in $\F 1$, then $a\in\F 1$ because
$\phi$ is nonzero. The counital formulas give
$\eps_t(T_{1,1})=\phi(1)1_H=\eps_s(T_{1,1})$.
\end{proof}

\subsection{Explicit parameters over the real and complex fields}

Theorem~\ref{higher-reconstruct} reduces classification on
$M_n(\F)$ to $n$-dimensional separable algebras with normalized
Frobenius systems. For $\F=\R$ or $\C$ the system can be described
in terms of a single invertible element of the base algebra.

\begin{proposition}\label{higher-param}
Let $B$ be a finite-dimensional semisimple algebra over
$\F=\R$ or $\C$. Put $\tau(x)=\operatorname{Tr}_{\F}(L_x)$ and
let $e_0=\sum_i u_i^0\ten v_i^0$ be its dual tensor in the
sense of \eqref{higher-frob}. All normalized Frobenius systems
on $B$ are given by
\begin{equation}\label{higher-g}
 \phi_g(x)=\tau(g^{-1}x),\qquad
 e_g=\sum_i u_i^0\ten g v_i^0,\qquad
 g\in B^\times,\quad
 \sum_i u_i^0g v_i^0=1 .
\end{equation}
For a fixed algebra $B$, two such systems give isomorphic
weak Hopf algebras if and only if $g$ and $g'$ belong
to the same $\operatorname{Aut}_{\F}(B)$-orbit.
\end{proposition}
\begin{proof}
The regular trace is symmetric and nondegenerate.
For a matrix block $M_d(\C)$ over $\C$,
$\tau(x)=d\operatorname{tr}(x)$ and
$e_0=d^{-1}\sum_{i,j} E_{ij}\ten E_{ji}$.
Thus $m(e_0)=1$. Direct products have the corresponding
blockwise systems. Over $\R$, the assertions follow by
complexification, which preserves the regular trace and
nondegeneracy. In particular $e_0$ is a normalized
Frobenius tensor. For any Frobenius functional $\phi$,
nondegeneracy of $\tau$ gives a unique $q\in B$ with
$\phi(x)=\tau(qx)$. Nondegeneracy of $\phi$ forces $q$
invertible: if $qx=0$ then $\phi(xy)=0$ for all $y$, hence
$x=0$, and left multiplication by $q$ is bijective.
Write $q=g^{-1}$.
The two Frobenius identities follow from
\[
 \sum_i u_i^0\phi_g(gv_i^0 x)=x,\qquad
 \sum_i\phi_g(xu_i^0)g v_i^0=g(g^{-1}x)=x.
\]
For any nondegenerate functional its dual tensor is
centralizing: contracting the second factor of $(x\ten1)e_g$
and $e_g(1\ten x)$ with $\phi_g(-y)$ gives $xy$ in both
cases. The remaining normalization is $m(e_g)=1$,
exactly the condition in \eqref{higher-g}.
Every algebra automorphism preserves the regular trace
(because $L_{\theta(x)}=\theta L_x\theta^{-1}$).
Therefore $\phi_{g'}\theta=\phi_g$ if and only if
$\theta(g)=g'$. Theorem~\ref{higher-reconstruct} completes
the proof.
\end{proof}

In particular, for a matrix block $M_d(\F)$ over $\F$,
\begin{equation}\label{higher-matrix-parameter}
 \sum_{i,j} \frac1d E_{ij}gE_{ji}
 =\frac{\operatorname{tr}(g)}d\,1,\qquad
 \phi_g(x)=d\operatorname{tr}(g^{-1}x).
\end{equation}
This is the trace condition of the minimal weak Hopf
construction in \cite[Proposition~3.4]{Nikshych}.
For a commutative semisimple algebra $B$, the normalization
in \eqref{higher-g} instead reads $g=1$.

\begin{theorem}\label{higher-commutative-class}
For a fixed $M_n(\C)$ the weak Hopf structures with
commutative target algebra form exactly one isomorphism class.
For a fixed $M_n(\R)$ those with commutative target algebra
form exactly $\lfloor n/2\rfloor+1$ classes, represented by
\begin{equation}\label{higher-etale}
 B_r=\R^{n-2r}\oplus\C^r,\qquad
 0\le r\le\lfloor n/2\rfloor,\qquad \phi=\tau .
\end{equation}
Every such structure is cocommutative, has involutory
antipode and has a unique normalized two-sided integral.
For $n\le3$ these lists exhaust \emph{all} structures.
\end{theorem}
\begin{proof}
A commutative separable algebra of dimension $n$ over $\C$
is $\C^n$; over $\R$ its field factors are $\R$ and $\C$,
giving \eqref{higher-etale}. They are distinguished by
the numbers of each type of simple factor. By
Proposition~\ref{higher-param} their Frobenius systems are
unique. In particular, for $B=\C^n$ with coordinate
idempotents $p_i$, the structure on the elementary
endomorphisms $e_{ij}(p_k)=\delta_{jk}p_i$ satisfies
\[
 \D(e_{ij})=e_{ij}\ten e_{ij},\qquad
 \eps(e_{ij})=1,\qquad S(e_{ij})=e_{ji}
 \quad(1\le i,j\le n).
\]
Indeed $s(p_i)=p_i\ten p_i$ and
$m(p_i\ten p_j)=\delta_{ij}p_i$. The real constructions
become this model upon complexification, so they too are
cocommutative and have $S^2=\id$.
In every case $\phi(1)=n$, giving the integral assertion
by Corollary~\ref{higher-integrals}. Finally a noncommutative
simple factor of a separable algebra over $\C$ or $\R$ has
dimension at least four, by the matrix decomposition
(over $\R$ the division factors are $\R,\C,\mathbb H$).
Thus the target is commutative when $n\le3$.
\end{proof}

For any $n$, conversely, cocommutativity forces $H_t=H_s$
(the left and right legs of $\D(1)$ span $H_s$ and $H_t$).
Since the two base algebras commute elementwise, this forces
them to be commutative. Thus Theorem~\ref{higher-commutative-class}
also classifies the cocommutative weak Hopf structures on
the real and complex matrix algebras of arbitrary size.
In the real case the conjugation on the complex group-like
matrix units is induced by an involution on the $n$ diagonal
indices. The number of transposed pairs is exactly $r$ in
\eqref{higher-etale}. Theorem~\ref{realclass} is the case $n=2$.

\subsection{The first noncommutative bases: the tensor square}

For the next matrix size, the full classification differs
from the preceding finite list. In particular
\[
 \A_{\R}\ten_{\R}\A_{\R}\cong M_4(\R),
 \qquad
 \A_{\C}\ten_{\C}\A_{\C}\cong M_4(\C).
\]
These are tensor products of associative algebras; the
weak Hopf structures constructed below need not be tensor
products of structures on the individual Cartan factors.

\begin{theorem}\label{higher-four}
All weak Hopf structures on $M_4(\C)$ and $M_4(\R)$ are
classified by the following table. For the commutative bases
$\phi=\tau$, and for the noncommutative bases $\phi=\phi_g$
from \eqref{higher-g}.
\[
\begin{array}{c|l|l}
 \F & B=H_t & \text{parameters up to base isomorphism}\\ \hline
 \C & \C^4 & g=1\\
 \C & M_2(\C) & \operatorname{tr}(g)=2,\ g\text{ invertible, up to similarity}\\ \hline
 \R & \R^4,\ \R^2\oplus\C,\ \C^2 & g=1\text{ for each base}\\
 \R & M_2(\R) & \operatorname{tr}(g)=2,\ g\text{ invertible, up to similarity}\\
 \R & \mathbb H & g=1+t\mathrm{i},\ t\in\R,\ t\ge0
\end{array}
\]
For either matrix base row, an equivalent nonredundant
parameterization consists of $g=1_B$ and the nonscalar matrices
\begin{equation}\label{higher-companion}
 g_\delta=\begin{pmatrix}0&-\delta\\1&2\end{pmatrix},
 \qquad \delta\in\F^\times.
\end{equation}
In particular there are infinitely many pairwise nonisomorphic
weak Hopf structures on the real Cartan tensor square.
\end{theorem}
\begin{proof}
By Theorem~\ref{central-simple} the target algebra has
dimension four. The Artin--Wedderburn decomposition over
$\C$ or $\R$ gives exactly the bases listed. For the
matrix bases, \eqref{higher-matrix-parameter} gives the
trace-two condition. Every automorphism of $M_2(\F)$
is inner. A nonscalar $2\times2$ matrix is cyclic: if
every nonzero vector were an eigenvector, comparison
on the sum of two independent vectors would force it
to be scalar. For a cyclic vector $v$, in the basis
$v,gv$, Cayley--Hamilton gives \eqref{higher-companion}
with $\delta=\det(g)$. This matrix is nonscalar,
and invertibility is equivalent to $\delta\ne0$.
For $\delta=1$ the scalar matrix $1_B$ and the cyclic
matrix are distinct similarity classes.

For $B=\mathbb H$, using the usual quaternion units
$\mathrm i,\mathrm j,\mathrm k$,
\[
 \tau(x)=4\operatorname{Re}x,\qquad
 e_0=\tfrac14(1\ten1-\mathrm i\ten\mathrm i
                      -\mathrm j\ten\mathrm j-\mathrm k\ten\mathrm k).
\]
Direct multiplication gives
\[
 \tfrac14(g-\mathrm i g\mathrm i
             -\mathrm j g\mathrm j-\mathrm k g\mathrm k)
      =\operatorname{Re}g .
\]
Thus $g$ has scalar part $1$. Write $g=1+v$ with $v$
pure imaginary. Its conjugacy class under quaternion
automorphisms is determined precisely by $t=|v|$:
automorphisms preserve the scalar and the square of a
pure imaginary element; the unit quaternion conjugations
act transitively on each sphere of nonzero imaginary vectors.
For the latter fact, if $u$ is a unit imaginary quaternion
other than $-\mathrm i$, then $(u+\mathrm i)\mathrm i
=u(u+\mathrm i)$; for $u=-\mathrm i$ use $\mathrm j$.
Hence each class has representative $1+t\mathrm i$,
and all such representatives are invertible.
Proposition~\ref{higher-param} distinguishes all classes
in each row, and nonisomorphic bases distinguish the rows.
\end{proof}

More generally, for any $n\ge4$ and $\F=\R$ or $\C$, take
$B=\F^{n-4}\oplus M_2(\F)$ and the parameter
$g=(1,g_\delta)$, omitting the first factor if $n=4$.
The parameter on the matrix factor is preserved up to
similarity by every automorphism of $B$; consequently
$M_n(\F)$ has infinitely many weak Hopf isomorphism classes.
Thus $n=4$ is exactly the first matrix size at which
the finite classification in Theorem~\ref{higher-commutative-class}
ceases to be exhaustive.

The appearance of $\mathbb H$ as a \emph{base} does not
contradict Corollary~\ref{quaternion-obstruction}: the
underlying algebra here is $\operatorname{End}_{\R}(\mathbb H)$,
not $\mathbb H$ itself. Also, if one forms tensor products
of the structures of Theorem~\ref{realclass}, their target
algebras are tensor products of $\R^2$ and $\C$; they give
$\R^4$ or $\C^2$, but neither $\R^2\oplus\C$ nor a
noncommutative base in Theorem~\ref{higher-four}. Hence even
among the commutative-base classes, the tensor-product
construction is not exhaustive.

\begin{example}\label{higher-deform-example}
Take $B=M_2(\F)$ and $g=\operatorname{diag}(a,2-a)$,
where $a(2-a)\ne0$. Real or complex $4\times4$ matrices
are realized as endomorphisms of the four-dimensional
vector space $B$, with the basis of its four matrix units.
The formulas are particularly simple:
\begin{equation}\label{higher-explicit4}
 \begin{split}
 \phi_g(x)&=2\operatorname{tr}(g^{-1}x),\qquad
 s(x)=\tfrac12\sum_{i,j=1}^2 xE_{ij}\ten g E_{ji},\\
 \D(f)(x\ten y)&=\tfrac12\sum_{i,j=1}^2
                  f(xy)E_{ij}\ten g E_{ji},\\
 S(f)&\text{ is determined by }\ 
 \operatorname{tr}(g^{-1}xS(f)(y))
   =\operatorname{tr}(g^{-1} f(x)y).
 \end{split}
\end{equation}
The Nakayama automorphism is $\nu(x)=g^{-1}xg$, and
\eqref{higher-ST} yields $S^2(f)=\nu f\nu^{-1}$.
If $a\ne1$, $S^2$ is not the identity: already on
$L_{E_{12}}$, $S^2(L_{E_{12}})=\frac{2-a}{a}L_{E_{12}}$.
In particular these structures cannot be isomorphic to
those with commutative base. The trace
\[
 \eps(1_H)=2\operatorname{tr}(g^{-1})
           =\frac{4}{a(2-a)}
\]
is itself an isomorphism invariant. On the real range
$0<a\le1$ it separates all parameters. The matrix-base
construction in this example is the specialization of
the known minimal weak Hopf family
\cite[Proposition~3.4]{Nikshych}; its use here identifies
where infinite moduli enter Cartan matrix algebras.
\end{example}

\begin{example}[Failure of a normalized two-sided integral]\label{higher-five}
For $B=\R\oplus M_2(\R)$, take
$g=(1,\operatorname{diag}(1+\sqrt5,1-\sqrt5))$.
This satisfies the normalization, since the matrix
trace is $2$. Its matrix determinant is $-4$ and
\[
 \phi_g(1)=1+2\operatorname{tr}
 \begin{pmatrix}(1+\sqrt5)^{-1}&0\\0&(1-\sqrt5)^{-1}\end{pmatrix}
 =1+\frac{4}{-4}=0.
\]
The corresponding weak Hopf algebra $M_5(\R)$
has left and right integrals of dimension five and nonzero
two-sided integrals, but no normalized two-sided integral.
This follows from Corollary~\ref{higher-integrals}, and
shows why the normalization result for Cartan numbers
does not extend to arbitrary matrix size.
\end{example}

\subsection{Higher matrix size over the dual-number ring}

The relative rigidity in Section~\ref{sec:dual} is a property
of the commutative-base models. It extends to such reductions
in any size, but fails at the first noncommutative base.

\begin{proposition}\label{higher-dual-comm}
Let $\mathbb D=\R[\eta]/(\eta^2)$ and let $H$ carry a
$\mathbb D$-linear weak Hopf structure on $M_n(\mathbb D)$.
If the target algebra of its real reduction $\bar H$ is
commutative, the structure is isomorphic to the scalar
extension of $\bar H$ by a unique isomorphism inducing the
identity on $\bar H$.
In particular this holds for every structure when $n\le3$.
\end{proposition}
\begin{proof}
After complexification and reduction, the coalgebra has the
$n^2$ group-like matrix units of
Theorem~\ref{higher-commutative-class}. The convolution
dual thus reduces to $\C^{n^2}$. Apply
Lemma~\ref{liftprod} with $m=n^2$: its unique orthogonal
idempotents have dual group-like lifts, forming a basis.
Exactly as in Theorem~\ref{dualityrigidity}, multiplicativity
fixes the matrix-unit products (each product is zero or a
group-like element, and a nonzero group-like element has
counit $1$); the antipode is forced by the matrix-unit
identities. Complex conjugation permutes the lifts by
uniqueness according to its permutation of the reduced
matrix units, so the unique identity-reducing isomorphism
descends over $\mathbb D$. The last assertion follows from
Theorem~\ref{higher-commutative-class}.
\end{proof}

\begin{theorem}\label{higher-dual-failure}
There exists a $\mathbb D$-linear weak Hopf structure on
\[
 \A_{\mathbb D}\ten_{\mathbb D}\A_{\mathbb D}
 \cong M_4(\mathbb D)
\]
which is not isomorphic to the scalar extension of its real
reduction, even without the requirement that the isomorphism
induce the identity.
\end{theorem}
\begin{proof}
Use $B=M_2(\mathbb D)$, and let
\[
 g_\eta=\begin{pmatrix}1/2+\eta&0\\0&3/2-\eta\end{pmatrix}.
\]
Both entries are units, $\operatorname{tr}(g_\eta)=2$, and
the tensor in \eqref{higher-g} with the matrix formula
\eqref{higher-matrix-parameter} gives a Frobenius system
over $\mathbb D$. The elementary calculations in
Theorem~\ref{higher-reconstruct} apply over $\mathbb D$
since $B$ is finite free and the Frobenius pairing has
dual bases. Hence the formula gives a weak Hopf structure
on $\operatorname{End}_{\mathbb D}(B)=M_4(\mathbb D)$.
Reducing modulo $\eta$ gives the structure with
$g_0=\operatorname{diag}(1/2,3/2)$.
Now
\[
 g_\eta^{-1}=\operatorname{diag}(2-4\eta,\ 2/3+4\eta/9),
 \qquad
 \eps_\eta(1)=2\operatorname{tr}(g_\eta^{-1})
              =16/3-64\eta/9 .
\]
In the scalar extension of the real reduction the same
invariant is $16/3$. An isomorphism of $\mathbb D$-linear
weak Hopf algebras must preserve the unit and counit,
so the two structures cannot be isomorphic.
\end{proof}

The last theorem provides a contrast with
Theorem~\ref{dualityrigidity}: first-order rigidity holds
for the Cartan algebra itself, but genuine first-order
variation is already possible on its tensor square.
\section{Conclusion}
We have verified the two parameter families of the hybrid
construction, identified their shared matrix-unit weak Hopf
structure, and expressed the corresponding maps, counital
subalgebras and integrals in Cartan coordinates. Allowing an
arbitrary shear parameter provides real as well as complex
split formulas. The classification over $\C$ shows that all
weak Hopf structures on the complex Cartan algebra have the
same group-like matrix-unit form. Real conjugation leads to
exactly two real classes, whose counital algebras are
$\R\oplus\R$ and $\C$, respectively. These are the pair-groupoid
model and the endomorphism model for $\C/\R$
\cite{Szlachanyi,Kadison}, expressed in the Cartan basis. Their integral spaces
have dimension two on each side, with a unique normalized
two-sided integral.

These arguments separate three questions that would otherwise
be conflated: the formulation of a structure in a particular
basis, its transport along an algebra isomorphism, and its
classification up to weak Hopf isomorphism. For the dual-number ring, Theorem~\ref{dualityrigidity} settles
the rank-four case: every lift is isomorphic to the scalar
extension of its reduction by an isomorphism inducing the
identity. Corollary~\ref{infinitesimal} further describes
all such lifts on the fixed algebra by inner derivations.
Theorems~\ref{central-simple} and~\ref{higher-reconstruct}
show that the fixed central simple algebra problem is
equivalent to the classification of normalized Frobenius
systems on separable target algebras. This gives the
class count in Theorem~\ref{higher-commutative-class}
over $\R$ (namely $\lfloor n/2\rfloor+1$), and the
complete size-four classification in
Theorem~\ref{higher-four}. The nonsplit quaternion
division algebra cannot itself admit a weak Hopf structure,
but it can occur as a target algebra on $M_4(\R)$.
The classical minimal weak Hopf families of
\cite{Nikshych} in this setting have infinitely many
isomorphism classes. In contrast to the relative rigidity
of the commutative-base models, Theorem~\ref{higher-dual-failure}
exhibits a nontrivial first-order lift on the Cartan tensor square.
A further question is to classify all lifts of noncommutative-base
models to higher nilpotent coefficient rings, including whether
their deformations are determined by a deformation of the base
Frobenius functional alone.

\section{AI Declaration}
ChatGPT (6.2-Sol) was used to develop the mathematics of the original version of this manuscript.
ChatGPT also assisted with the literature comparison, the dual-number argument, the higher-matrix classification and the preparation of this paper.


\begin{thebibliography}{99}
\raggedright
\bibitem{BNS}
G.~B\"ohm, F.~Nill and K.~Szlach\'anyi,
Weak Hopf algebras I: Integral theory and $C^*$-structure,
\emph{J. Algebra} \textbf{221} (1999), 385--438.
\href{https://doi.org/10.1006/jabr.1999.7984}{doi:10.1006/jabr.1999.7984}.

\bibitem{KN}
L.~Kadison and D.~Nikshych,
Frobenius extensions and weak Hopf algebras,
\emph{J. Algebra} \textbf{244} (2001), 312--342.

\bibitem{NV}
D.~Nikshych and L.~Vainerman,
Finite quantum groupoids and their applications,
in \emph{New Directions in Hopf Algebras},
Math. Sci. Res. Inst. Publ. \textbf{43},
Cambridge Univ. Press, Cambridge, 2002, pp.~211--262.

\bibitem{Szlachanyi}
K.~Szlach\'anyi,
Galois actions by finite quantum groupoids,
in L.~Vainerman (ed.), \emph{Locally Compact Quantum Groups and Groupoids},
IRMA Lectures in Mathematics and Theoretical Physics, vol.~2,
de Gruyter, Berlin, 2003, pp.~105--126.
\href{https://doi.org/10.1515/9783110200058.105}{doi:10.1515/9783110200058.105}.
Preprint: \href{https://arxiv.org/abs/math/0205229}{arXiv:math/0205229}.


\bibitem{Schauenburg}
P.~Schauenburg,
Weak Hopf algebras and quantum groupoids,
\emph{Banach Center Publ.} \textbf{61} (2003), 171--188.
\href{https://doi.org/10.4064/bc61-0-12}{doi:10.4064/bc61-0-12}.
Preprint: \href{https://arxiv.org/abs/math/0204180}{arXiv:math/0204180}.

\bibitem{Nikshych}
D.~Nikshych,
On the structure of weak Hopf algebras,
\emph{Adv. Math.} \textbf{170} (2002), 257--286.
\href{https://doi.org/10.1006/aima.2002.2081}{doi:10.1006/aima.2002.2081}.
Preprint: \href{https://arxiv.org/abs/math/0106010}{arXiv:math/0106010}.

\bibitem{Kadison}
L.~Kadison,
Finite depth and Jacobson--Bourbaki correspondence,
\emph{J. Pure Appl. Algebra} \textbf{212} (2008), 1822--1839.
\href{https://doi.org/10.1016/j.jpaa.2007.11.007}{doi:10.1016/j.jpaa.2007.11.007}.
Preprint: \href{https://arxiv.org/abs/0707.3756}{arXiv:0707.3756}.

\bibitem{AM}
M.~Aguiar and S.~Mahajan,
\emph{Topics in Hyperplane Arrangements},
Mathematical Surveys and Monographs, vol.~226,
American Mathematical Society, Providence, RI, 2017.
See Appendix D.7 (lifting idempotents).

\bibitem{Ozturk}
\.{I}.~\"Ozt\"urk,
Introduction to Cartan numbers and some geometric applications,
\emph{Math. Methods Appl. Sci.} \textbf{46} (2023), 7514--7542.
\href{https://doi.org/10.1002/mma.8982}{doi:10.1002/mma.8982}.

\bibitem{Ozdemir}
M.~\"Ozdemir,
Introduction to hybrid numbers,
\emph{Adv. Appl. Clifford Algebr.} \textbf{28} (2018), Article 11.

\bibitem{TC}
J.~Tang and Q.~Chen,
Weak Hopf algebra structures on hybrid numbers,
\emph{Symmetry} \textbf{17} (2025), Article 828.
\href{https://doi.org/10.3390/sym17060828}{doi:10.3390/sym17060828}.
Preprint: \href{https://arxiv.org/abs/2410.02313}{arXiv:2410.02313}.

\end{thebibliography}
\end{document}